\documentclass[11pt,a4paper]{amsart}

\usepackage[margin=65.28bp]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[colorlinks,linkcolor=blue,anchorcolor=blue,citecolor=blue]{hyperref}

\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CB}{\mathcal{B}}
\newcommand{\CC}{\mathcal{C}}
\newcommand{\CE}{\mathcal{E}}
\newcommand{\CM}{\mathcal{M}}
\newcommand{\CN}{\mathcal{N}}
\newcommand{\CR}{\mathcal{R}}
\newcommand{\CS}{\mathcal{S}}
\newcommand{\CT}{\mathcal{T}}
\newcommand{\CW}{\mathcal{W}}
\newcommand{\CX}{\mathcal{X}}

\newcommand{\br}{\boldsymbol{r}}

\newcommand{\bh}{\boldsymbol{h}}

\newcommand{\bw}{\boldsymbol{w}}
\newcommand{\bd}[1]{\boldsymbol{#1}}
\DeclareMathOperator{\sgn}{sgn}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}

\hypersetup{
    unicode   = true,
    pdftitle  = {Poissonian correlations for αn\textasciicircum θ and lattice points. II. Higher-order correlation},
    pdfauthor = {Hongliang Wang}
}

\allowdisplaybreaks

\title[Poissonian higher-order correlations and lattice points]{Poissonian correlations for $\alpha n^\theta$ and lattice points.\\II. Higher-order correlation}

\author{Hongliang Wang}
\address{Department of Mathematics and Statistics, University of Turku, Turku, Finland}
\email{hongliang.wang00@gmail.com}

\thanks{This paper is a companion to Part~I and contains complete proofs of the results on higher-order correlations announced therein. The author is currently rewriting the manuscript to improve the exposition.}

\begin{document}

\begin{abstract}
For every $\alpha>0$, we establish Poissonian $k$-point correlations for the sequence $(\alpha n^\theta)_{n\in\NN}$ whenever $0<\theta\leq1/(2k-1)$ for $3\leq k\leq8$, and whenever $0<\theta\leq4/(3k^{3/2})$ for $k\geq9$. This improves the range $0<\theta<1/(k^2+k-1)$ obtained by Lutsko and Technau. We generalise the lattice-point approach developed in Part~I to higher dimensions by combining Poisson summation with a square function estimate of Guth and Maldague. Under a suitable conjectural moment estimate, this approach would yield the range $0<\theta<1/(2k-1)$ for every $k\geq3$, matching the conjectured order of magnitude in $k$.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}

Let $k\geq2$ be an integer. A sequence $(x_n)_{n\in\NN}$ of real numbers is said to have \emph{Poissonian $k$-point correlations} if for every continuous compactly supported function $f$ on $\RR^{k-1}$,
    \begin{equation}
    \label{eq:correlations}
    \lim_{N\to\infty}\CR_k(f,N) = \int_{\RR^{k-1}}f(\bd u)\,d\bd u,
    \end{equation}
where
    \[
    \CR_k(f,N) \coloneqq \frac{1}{N}\sum_{\bd n\in[1,N]^k}^*\sum_{\bd r\in\ZZ^{k-1}}f\big(N(x_{n_1}-x_{n_k}-r_1),\ldots,N(x_{n_{k-1}}-x_{n_k}-r_{k-1})\big).
    \]
Here and throughout the paper, a starred sum runs over ordered tuples of pairwise distinct integers. 

The sum over $\br$ ensures that $\CR_k(f,N)$ depends only on the fractional parts of the $x_n$. Thus the $k$-point correlation describes the local distribution of the sequence modulo one on the scale of the mean spacing $1/N$. We take all differences with respect to $x_{n_k}$. The signed successive differences used in the moment calculation of Lutsko and Technau~\cite[Section~3.3]{LT26} give an equivalent formulation, since the two systems of differences are related by a unimodular linear transformation.

In Part~I of this series~\cite{W26+}, the author studied the pair correlation of the sequence $(\alpha n^\theta)_{n\in\NN}$ for fixed $\alpha>0$ and small $\theta>0$. In the present paper, we study the higher-order correlations of the same sequence.

For pair correlation, the metric theory for sequences of real powers is well developed. Rudnick and Sarnak~\cite{RS98} established Poissonian pair correlation for almost every $\alpha$ when $\theta$ is an integer at least $2$. For non-integral $\theta$, Aistleitner, El-Baz and Munsch~\cite{AEM21} and Rudnick and Technau~\cite{RT22} obtained the same conclusion for $\theta>1$ and $0<\theta<1$, respectively. For higher-order correlations, Technau and Yesha~\cite{TY23} proved that $(n^\theta)$ has Poissonian $k$-point correlations for almost every $\theta>4k^2-4k-1$. More recently, Lutsko, Rome and Technau~\cite[Theorem~2]{LRT26+} obtained Poissonian $k$-point correlations for $(\alpha n^d)$ for almost every $\alpha$ and all integers $d$ sufficiently large in terms of $k$.

For results valid for every $\alpha>0$, the situation is rather different. Lutsko, Sourmelidis and Technau~\cite{LST25} established Poissonian pair correlation for the sequence $(\alpha n^\theta)$ whenever $0<\theta<14/41$. This range was subsequently extended to $0<\theta<43/117$ by Radziwi{\l}{\l} and Shubin~\cite{RS24}, and to $0<\theta<77/208$ by the author in Part~I. For higher-order correlations, Lutsko and Technau~\cite[Theorem~1.1]{LT26} proved that for every $\alpha>0$ and integer $k\geq3$, $(\alpha n^\theta)$ has Poissonian $k$-point correlations whenever
    \begin{equation}
    \label{eq:intro LT}
    0 < \theta < \frac{1}{k^2+k-1}.
    \end{equation}
For the more slowly growing sequences $(\alpha(\log n)^A)$, they established Poissonian correlations of all orders for every $\alpha>0$ and $A>1$, and consequently Poissonian nearest-neighbour spacings~\cite{LT25}.

Our main result extends the range of $\theta$ in~\eqref{eq:intro LT}.

\begin{theorem}
\label{thm:main}
Let $\alpha>0$ and $k\geq3$ be an integer. Then the sequence $(\alpha n^\theta)$ has Poissonian $k$-point correlations whenever
    \begin{equation}
    \label{eq:intro range}
    0 < \theta \leq
    \begin{cases}
    \displaystyle\frac{1}{2k-1} & \text{if} \ 3\leq k\leq8, \\[7pt]
    \displaystyle\frac{4}{3k^{\frac{3}{2}}} & \text{if} \ k\geq9.
    \end{cases}
    \end{equation}
\end{theorem}

Lutsko and Technau~\cite[Conjecture~1.2]{LT26} conjectured that the conclusion of Theorem~\ref{thm:main} holds for $0<\theta<1/k$. The endpoint $\theta=1/k$ is a genuine obstruction to a result valid for every $\alpha>0$. Indeed, if $\alpha=1$ and $\theta=1/k$, the terms indexed by perfect $k$-th powers alone contribute $(1+o(1))f(\bd0)$ to the normalised correlation, since there are $\lfloor N^{1/k}\rfloor$ such indices. Taking $f\geq0$ with $f(\bd0)>\int f$ proves the assertion.

For $3\leq k\leq8$, the denominator of the upper endpoint in~\eqref{eq:intro range} is linear in $k$, as in the conjectured range. For $k\geq9$, we improve the order of magnitude of the upper endpoint from $1/k^2$ in~\eqref{eq:intro LT} to $1/k^{3/2}$, compared with the conjectured $1/k$. Table~\ref{tab:intro comparison} gives a numerical comparison for selected values of $k$. The proof gives a slightly larger range for $3\leq k\leq8$ and a more precise bound for large $k$, which we discuss in Section~\ref{sec:range}.

\begin{table}[ht]
    \centering
    \renewcommand{\arraystretch}{1.2}
    \begin{tabular}{c|ccc}
        $k$ & Lutsko--Technau & Theorem~\ref{thm:main} & Conjecture \\
        \hline
        $3$   & $1/11$    & $1/5$   & $1/3$   \\
        $4$   & $1/19$    & $1/7$   & $1/4$   \\
        $6$   & $1/41$    & $1/11$  & $1/6$   \\
        $8$   & $1/71$    & $1/15$  & $1/8$   \\
        \hline
        $16$  & $1/271$   & $1/48$  & $1/16$  \\
        $36$  & $1/1331$  & $1/162$ & $1/36$  \\
        $64$  & $1/4159$  & $1/384$ & $1/64$  \\
        $100$ & $1/10099$ & $1/750$ & $1/100$
    \end{tabular}
    \caption{Comparison of the upper endpoints of the ranges of $\theta$.}
    \label{tab:intro comparison}
\end{table}

In Part~I, we counted lattice points in thin regions lying between nearby level curves of a power-difference function. There are now $k-1$ differences, all involving a common variable. We integrate over a common centre for $k$ short intervals on the circle. Lifting each interval to the real line gives an integer level for each of the $k$ coordinates. For a fixed centre the spacing of consecutive terms ensures that distinct indices correspond to distinct levels. Thus the distinctness condition can be imposed before applying Poisson summation.

The use of a common centre is closely related to the moment argument of Lutsko and Technau~\cite{LT26}. They complete the sum over the indices, identify the contributions of repeated indices combinatorially and apply van der Corput's $B$-process twice. Our reduction gives oscillatory integrals of a similar form directly by inversion on each level. In estimating these integrals we count the configurations for which several derivatives of the phase are simultaneously small. For this purpose we use two moment estimates, both based on the square function estimate for cones over the moment curve of Guth and Maldague~\cite{GM26}.

For small orders, retaining the different widths of the conditions on the derivatives is important. We combine the square function estimate on short arcs with estimates for integer and rational points close to planar curves. At $\theta=1/(2k-1)$, even the contribution of ordinary stationary points would be too large if we estimated the integrals individually. We obtain cancellation between the corresponding stationary values by applying a derivative estimate of Heath-Brown~\cite{HB17} in the frequency variables.

For large orders we make use of the fact that the levels are integers. By adjoining power sums of low degree we can apply the square function estimate in a higher dimension, where it holds for a larger range of moments. The number of possible values of the additional sums is sufficiently small to give a net gain. In Appendix~\ref{sec:limitations} we discuss the limitations of these arguments. In Appendix~\ref{sec:criterion} we give a different sufficient condition, involving just the first derivative, which would yield the linear range $0<\theta<1/(2k-1)$ for every $k$.

\subsection*{Methodology of AI use}

Recognising that the argument for pair correlation in Part~I could be generalised to higher dimensions, the author supplied ChatGPT (OpenAI, GPT-6.3 Astra) with the final version of that manuscript to investigate the attainable range of $\theta$ for higher-order correlations. ChatGPT was subsequently used in developing the arguments, drafting the present version of the manuscript and assisting the author in reviewing the proofs.

\section*{Acknowledgements}

The author is supported by the Research Council of Finland under grants 364214 and 370133. This work was supported in part by a grant of access to OpenAI models through the ChatGPT for Academic Researchers program. 

\section{Reduction to lattice point counting}
\label{sec:reduction}

Throughout the paper $\alpha>0$ is fixed. We write $\NN$ for the positive integers. We suppress dependence on $\alpha$ in function notation and in the implied constants. We also allow the constants to depend on the fixed order, the exponent and any fixed test functions. We write $e(x)\coloneqq\exp(2\pi ix)$ and use $\|x\|$ for the distance from $x$ to the nearest integer. For vectors we use the maximum norm $|\bd x|$. The letter $\varepsilon$ denotes an arbitrarily small positive constant which may vary from one occurrence to the next, and implied constants may depend on it.

\subsection{Integer levels}

Put
    \[
    \Theta \coloneqq \frac{1}{\theta} \quad \text{and} \quad R \coloneqq \alpha N^\theta.
    \]
For each $\br\in\ZZ^{k-1}$, the summand defining $\CR_k(f,N)$ is supported, for some fixed $A>0$, on the lattice points in the region
    \[
    \left\{\bd x\in(0,N]^k:\max_{1\leq i<k}\left|\alpha(x_i^\theta-x_k^\theta)-r_i\right| \leq \frac{A}{N}\right\}.
    \]
One way to count these points is to fix $x_k$ and invert the other $k-1$ inequalities. We shall find it convenient to treat all $k$ coordinates symmetrically.

Let $f_1,\ldots,f_k$ be smooth functions of compact support on $\RR$ and $w_1,\ldots,w_k$ be smooth functions of compact support in $(0,\infty)$. We consider the smoothed count
    \begin{equation}
    \label{eq:mixed count}
    \CC_k(N) \coloneqq \int_0^1\sum_{n_1,\ldots,n_k\in\NN}^*\prod_{j=1}^k\left(w_j\left(\frac{n_j}{N}\right)\sum_{\ell_j\in\ZZ}f_j\big(N(\alpha n_j^\theta-\ell_j-t)\big)\right)\,dt.
    \end{equation}
The integer $\ell_j$ specifies the level and $t$ is common to all the coordinates. Unfolding the sum over $\ell_k$ and putting $v\coloneqq N(\alpha n_k^\theta-\ell_k-t)$ and $r_i\coloneqq\ell_i-\ell_k$ gives the weighted analogue of $\CR_k(f,N)$ for $x_n=\alpha n^\theta$, with each index $n_j$ summed over $\NN$ with weight $w_j(n_j/N)$ and with test function
    \begin{equation}
    \label{eq:correlation test}
    f(\bd u) \coloneqq \int_\RR f_k(v)\prod_{i<k}f_i(v+u_i)\,dv.
    \end{equation}
For $0<\theta<1$, the spacing of consecutive $\alpha n^\theta$ on the supports is $\gg R/N$. Thus, for sufficiently large $N$, each level contains at most one contributing integer $n$ for any given $t$, and a given $n$ contributes to at most one level. We may therefore transfer the star in~\eqref{eq:mixed count} to the levels.

For fixed $\ell_j$ and $t$, the corresponding real variable is
    \[
    x_j = N\left(\frac{\ell_j+t+\frac{v_j}{N}}{R}\right)^\Theta \quad \text{where} \quad v_j\in\operatorname{supp}f_j.
    \]
In particular, the possible values of $x_j$ lie in an interval of length $O(1/R)$. Poisson summation in the $k$ variables gives the volume contribution at frequency zero. The remaining frequencies $\bd h\in\ZZ^k\setminus\{\bd0\}$ give rise to the phase
    \begin{equation}
    \label{eq:phase}
    \phi(t) \coloneqq N\sum_{j=1}^k h_j u_j(t)^\Theta \quad \text{where} \quad u_j(t) \coloneqq \frac{\ell_j+t}{R}.
    \end{equation}
Here $cR\leq\ell_j\leq CR$ for fixed $0<c<C$, and we may truncate at $|\bd h|\leq H\coloneqq\lceil R^{1+\tau}\rceil$, where $\tau>0$ can be taken arbitrarily small. We give the details in Section~\ref{sec:volume}.

\subsection{Small derivatives}

To see which configurations of levels and frequencies need to be counted, put
    \[
    \CT(\bd\ell,\bd h) \coloneqq \sup_{I\subseteq[0,1]}\left|\int_I e(\phi(t))\,dt\right|,
    \]
where $I$ ranges over intervals. A sufficient estimate for the contribution of the non-zero frequencies is
    \begin{equation}
    \label{eq:absolute sum}
    \frac{1}{R^k}\sum_{cR\leq\ell_1,\ldots,\ell_k\leq CR}^*\sum_{0<|\bd h|\leq H}\CT(\bd\ell,\bd h) = o(1).
    \end{equation}
We shall prove~\eqref{eq:absolute sum} when $\Theta>2k-1$ in the range of our result. At $\Theta=2k-1$ the left side is already bounded below by a positive constant, as we show in Appendix~\ref{sec:limitations}. For $\Theta$ at or slightly below this threshold, we first sum the contributions of stationary points with large second derivative over the frequencies.

Write
    \begin{equation}
    \label{eq:derivative sums}
    \CS_i(t) \coloneqq \sum_{j=1}^k h_j u_j(t)^{\Theta-i},
    \end{equation}
so that 
    \[
    \phi^{(i)}(t) = \frac{N\Theta(\Theta-1)\cdots(\Theta-i+1)}{R^i}\CS_i(t).
    \]
Fix a positive integer $m<\Theta$. If the integral over some interval has modulus at least $1/R^b$, then at some common point $t_0$ of its closure, for $1\leq i\leq m$, 
    \begin{equation}
    \label{eq:small derivatives}
    |\CS_i(t_0)| \ll R^{i(1+b)-\Theta}.
    \end{equation}
This follows from the derivative tests for oscillatory integrals, as we show in Section~\ref{sec:oscillation}. In particular, if we can show that the number of configurations with $\CT(\bd\ell,\bd h)\asymp1/R^b$ is $O(R^{k+b-\delta})$ for some fixed $\delta>0$, then their contribution at this scale is $O(1/R^\delta)$.

The point $t_0$ may vary with the configuration. To obtain counting problems at fixed points we use the relations
    \begin{equation}
    \label{eq:derivative recurrence}
    \CS_i'(t) = \frac{\Theta-i}{R}\CS_{i+1}(t).
    \end{equation}
For example, if $\CS_4(t_0)\ll1$ and the first three sums are $O(1/R)$ there, then $\CS_4(t)\ll R^\tau$ throughout $[0,1]$ by the bound $\CS_5(t)\ll H$. Thus the first three sums are $O(R^\tau/R)$ at zero. In other cases it is advantageous to use a finer subdivision of $[0,1]$.

\subsection{The two moment estimates}

For fixed $t\in[0,1]$ and $m\geq2$, put
    \[
    E(u) \coloneqq \frac{1}{\max\{1,R\|u\|\}} \quad \text{and} \quad V_m(x) \coloneqq (x^{\Theta-1},\ldots,x^{\Theta-m}).
    \]
We shall estimate the moments of
    \[
    F_m(\bd y) \coloneqq \frac{1}{R}\sum_{cR\leq\ell\leq CR}E\left(\bd y\cdot V_m\left(\frac{\ell+t}{R}\right)\right).
    \]
Given $\bd a=(a_1,\ldots,a_m)$, define
    \[
    \CB(\bd a) \coloneqq \prod_{i=1}^m[-R^{a_i},R^{a_i}], \qquad
    \CM_{m,k}(\bd a) \coloneqq \frac{1}{\operatorname{vol}\CB(\bd a)}\int_{\CB(\bd a)}F_m(\bd y)^k\,d\bd y.
    \]
The parameters $\Theta,R,t,c,C$ are suppressed. All moment estimates are uniform in $t$, for $R\geq2$ and fixed $0<c<C$. For a scalar $a$ we write $\CM_{m,k}(a)$ when all the $a_i$ equal $a$.

The relation with lattice points is as follows. Let $\CN_{m,k}(\bd a)$ count the ordered tuples $(\bd\ell,\bd h)$, with repetitions and zero frequencies allowed, satisfying
    \[
    cR \leq \ell_j \leq CR, \qquad |h_j| \leq H, \qquad |\CS_i(t)| \leq \frac{1}{R^{a_i}} \quad (1\leq i\leq m).
    \]
Then
    \begin{equation}
    \label{eq:moment reduction}
    \CN_{m,k}(\bd a) \ll (RH)^k\CM_{m,k}(\bd a).
    \end{equation}
The same upper bound holds for any translate of the box in the sums $\CS_i$, with any fixed enlargement. We prove~\eqref{eq:moment reduction} in Section~\ref{sec:oscillation}. In Part~I the corresponding input was a second moment of the differences between the lattice-point counts and the areas of the individual regions.

Suppose, for example, that we can move $t_0$ to zero and retain the bounds defining $\CN_{m,k}(\bd a)$. A moment bound of size $R^{\varepsilon-g}$ then gives $O(R^{2k-g+\varepsilon+k\tau})$ configurations by~\eqref{eq:moment reduction}. Comparing with the target $R^{k+b-\delta}$, we see that it suffices to have $g>k-b$. If instead we need a grid of $O(R^a)$ points, the requirement becomes $g>k-b+a$.

Our first proposition retains the different widths of the conditions in~\eqref{eq:small derivatives}. Throughout, terminating decimals denote exact rational numbers.

\begin{proposition}[Moments on rectangular boxes]
\label{prop:rectangular}
Let $3\leq k\leq13$ and $\Theta>2k-1-1/(k(2k+1))$. Put $s\coloneqq\min(k-3,5)$. For the choices of $\bd a$ and $g$ below we have, uniformly in $v$,
    \begin{equation}
    \label{eq:rectangular moments}
    \CM_{m,k}(\bd a) \ll_\varepsilon R^{\varepsilon-g}.
    \end{equation}
    \[
    \renewcommand{\arraystretch}{1.35}
    \begin{array}{c|c|c}
    m & \bd a & g \\ \hline
    2 & (1.70,0.35) & 3+0.21s \\
    3 & (1.005,1,v), \quad 0\leq v\leq1 & 3+(0.401+0.05v)s \\[1pt]
    4 & (1,1,1,0) & \min\left(k,2+\frac{k}{2},\frac{k+10}{3},7\right)
    \end{array}
    \]
\end{proposition}

For instance, take $k=8$ and $\Theta=15$. At $b=3$ the bounds in~\eqref{eq:small derivatives} for the first four sums are respectively $1/R^{11}$, $1/R^7$, $1/R^3$ and $R$, up to constants. By~\eqref{eq:derivative recurrence} we have $\CS_3(0)\ll R^\tau$, $\CS_2(0)\ll R^\tau/R$ and $\CS_1(0)\ll R^\tau/R^2$. The second row with $v=0$ gives $g=5.005$, just exceeding the required $k-b=5$. The width of order one for the third sum allows us to count at a single point.

This example also explains a restriction on extending the first range in Theorem~\ref{thm:main}. For $k=9$ and $\Theta=17$ the analogous scale is $b=7/2$, since $4(1+b)-\Theta=1$. The same box would require $g>11/2$. Yet for every fixed $k$,
    \[
    \CM_{3,k}(1.005,1,0) \gg \frac{1}{R^{5.005}},
    \]
since $F_3(\bd y)\gg1$ on a cube of side $c_1/R$ about the origin for sufficiently small $c_1>0$. Thus the estimate at $k=8$ is sharp up to the factor $R^\varepsilon$. A further improvement at $k=9$ would require, for example, retaining more of the precision of the first sum or using the signs of the oscillatory integrals.

Our second estimate gives a bound for higher moments at the expense of requiring smaller widths. Put
    \[
    T_d \coloneqq \frac{d(d+1)}{2}, \qquad q_d \coloneqq 1+T_d \qquad (d\geq0).
    \]

\begin{proposition}[Auxiliary power sums]
\label{prop:auxiliary}
Let $d\geq2$, $2\leq m\leq d+1$ and $\Theta>d+1$. Then
    \begin{equation}
    \label{eq:auxiliary moments}
    \CM_{m,q_d}(d-1) \ll_\varepsilon R^{T_{d+1-m}-q_d+\varepsilon}.
    \end{equation}
The same estimate holds on any translate of the box.
\end{proposition}

To explain the exponent, suppose that we have $m$ conditions and adjoin $r\coloneqq d+1-m$ further sums
    \[
    \sum_j h_j\ell_j^a \qquad (0\leq a<r).
    \]
For a fixed number of summands and $|h_j|\leq R$ the $a$th sum is an integer of size $O(R^{a+1})$. Thus there are $O(R^{T_r})$ possible vectors of values. We shall see the same factor arise in the moment estimate from the periodicity in the $r$ additional variables. Increasing the dimension from $m$ to $m+r$ increases the available moment order by $T_{m+r-1}-T_{m-1}$. After subtracting the loss $T_r$ in~\eqref{eq:auxiliary moments} we are left with a gain of $(m-1)r$. For $d$ of order $\sqrt{k}$ this allows us to take a moment of order $k$ even when we have substantially fewer than $d+1$ conditions.

\subsection{The square function estimate}

To estimate a moment of $F_m$, we majorise the summand by a trigonometric polynomial. Its frequencies in the $\bd y$ variables are of the form $hV_m(x)$, where $h$ is an integer and $x=(\ell+t)/R$. Keeping $h$ in an interval of a given size and letting $x$ vary gives a portion of a cone. A subdivision in the angular variable thus corresponds to a subdivision of the levels. The following estimate allows us to take advantage of bounds on these shorter intervals.

We state a consequence of the estimate for Taylor cones of Guth and Maldague~\cite{GM26}. Write
    \[
    \Phi_d(x) \coloneqq \left(1,x,\frac{x^2}{2!},\ldots,\frac{x^d}{d!}\right).
    \]

\begin{theorem}[Guth--Maldague]
\label{thm:cone}
Let $d\geq2$, let $U\geq2$ be dyadic and partition $[0,1]$ into intervals $I$ of length $1/(2^{100d}U)$. For each $I$ let $f_I$ be a Schwartz function on $\RR^{d+1}$ whose Fourier transform is supported in the $c_d/U^d$-neighbourhood of
    \[
    \{v\Phi_d(x):x\in I,\,\frac{3}{5}\leq v\leq\frac{9}{10}\},
    \]
where $c_d>0$ is sufficiently small. For $2\leq q\leq q_d$ we have
    \begin{equation}
    \label{eq:square function}
    \left\|\sum_I f_I\right\|_{L^q(\RR^{d+1})} \ll_{d,\varepsilon} U^\varepsilon\left\|\left(\sum_I|f_I|^2\right)^{\frac{1}{2}}\right\|_{L^q(\RR^{d+1})}.
    \end{equation}
\end{theorem}

Indeed, take the Taylor cone of order zero with scale $U^d$ in~\cite[(3), Propositions~1.1 and~1.2]{GM26}.\footnote{Here we use the numbering in arXiv:2309.13759v1.} In the frame $\Phi_d(x),\ldots,\Phi_d^{(d)}(x)$ the conditions on the coefficients are $1/2\leq|\lambda_0|\leq1$ and $|\lambda_j|\leq1/U^j$ for $1\leq j\leq d$. Since the frame has uniformly bounded inverse, the stated neighbourhood is contained in the corresponding Taylor sector. Invertible linear changes of frequency variables preserve~\eqref{eq:square function}.

Since $V_m(x)=x^{\Theta-1}(1,1/x,\ldots,1/x^{m-1})$, for $m\geq3$ we can use Theorem~\ref{thm:cone} after a linear change of coordinates and a bounded subdivision. When auxiliary powers are adjoined, the exponents need no longer be consecutive. In this case we apply the theorem successively on short intervals after a change of coordinates determined by the derivatives of the curve.

For $k=3,4$ we need only Proposition~\ref{prop:rectangular}. For $5\leq k\leq13$ we use the rectangular boxes for the larger values of $b$ and Proposition~\ref{prop:auxiliary} for the smaller ones. At each order $k\geq14$ the latter proposition suffices throughout the intermediate range of $b$.

In Sections~\ref{sec:volume}--\ref{sec:oscillation} we justify the reduction and treat ordinary stationary points. In Section~\ref{sec:range} we deduce Theorem~\ref{thm:main} from the two propositions. Section~\ref{sec:cone moments} proves Proposition~\ref{prop:auxiliary} and supplies the common moment estimates. Sections~\ref{sec:triples}--\ref{sec:rectangular} prove Proposition~\ref{prop:rectangular}.

\section{The volume and the error term}
\label{sec:volume}

\subsection{Poisson summation}

Fix $0<\theta<1$. We first evaluate the contribution of the zero frequency to~\eqref{eq:mixed count}. For $y>0$, put
    \[
    W_j(y) \coloneqq \Theta y^{\Theta-1}w_j(y^\Theta)
    \]
and extend $W_j$ by zero. On writing $y\coloneqq(\ell_j+t)/R$ and $\xi\coloneqq h_j/R$, put
    \[
    a_j(y,\xi) \coloneqq \int_\RR f_j(v)W_j\left(y+\frac{v}{NR}\right)e\left(NR\xi\left(\left(y+\frac{v}{NR}\right)^\Theta-y^\Theta\right)\right)\,dv
    \]
on a fixed compact subinterval of $(0,\infty)$ containing $\operatorname{supp}W_j$ in its interior, and zero elsewhere. We suppress the dependence on $N$. Uniformly for all sufficiently large $N$ we have
    \begin{equation}
    \label{eq:amplitude}
    \frac{\partial^{i+j'}}{\partial y^i\partial\xi^{j'}}a_j(y,\xi) \ll_{i,j',B} \frac{1}{(1+|\xi|)^B}
    \end{equation}
for any non-negative integers $i,j',B$. Indeed, the coefficient of $\xi$ in the phase has bounded derivatives of every fixed order and its derivative with respect to $v$ is bounded away from zero. The estimate follows by differentiation and repeated integration by parts.

After transferring the distinctness condition to the levels, we apply Poisson summation in each $n_j$. Changing variables as in Section~\ref{sec:reduction}, and reversing the signs of the frequencies, gives
    \begin{equation}
    \label{eq:poisson}
    \CC_k(N) = \frac{1}{R^k}\sum_{\bd\ell}^*\sum_{\bd h\in\ZZ^k}\int_0^1e(\phi(t))\prod_{j=1}^k a_j\left(u_j(t),\frac{h_j}{R}\right)\,dt.
    \end{equation}
The sum over the levels is restricted as in~\eqref{eq:absolute sum}, with $c,C$ chosen to leave a fixed margin on either side of the supports. By~\eqref{eq:amplitude} the terms with $|\bd h|>H$ contribute $O_B(R^{k-\tau(B-1)})$ for $B>1$.

At $\bd h=\bd0$ the terms with repeated levels would contribute $O(1/R)$. Including these terms and using the Riemann sum for each $W_j$, uniformly in $t$ and $v$, we obtain
    \begin{equation}
    \label{eq:volume}
    \CC_k(N) = \prod_{j=1}^k\left(\int_\RR f_j(v)\,dv\int_0^\infty w_j(x)\,dx\right)+\CE_k(N)+O\left(\frac{1}{R}\right),
    \end{equation}
where $\CE_k(N)$ denotes the part of~\eqref{eq:poisson} with $0<|\bd h|\leq H$. Partial integration and~\eqref{eq:amplitude} show that~\eqref{eq:absolute sum} implies $\CE_k(N)=o(1)$.

\subsection{Removing the weights}

\begin{lemma}
\label{lem:weights}
Suppose that $\CE_j(N)=o(1)$ for every choice of the test functions and weights at each order $2\leq j\leq k$. Then $(\alpha n^\theta)$ has Poissonian $k$-point correlations.
\end{lemma}

\begin{proof}
The asymptotic formula at order one follows directly by integration. We first show that for $1\leq M\leq N$ and fixed $A>0$,
    \begin{equation}
    \label{eq:short segment}
    \int_0^1\left(\sum_{\frac{M}{2}<n\leq M}\bd1_{\{\|\alpha n^\theta-t\|\leq\frac{A}{N}\}}\right)^k\,dt \ll_A \frac{M}{N}.
    \end{equation}
For $N=M$, expand the power and group the tuples according to which indices coincide. For a partition into $j$ classes the contribution is bounded by a count of the form~\eqref{eq:mixed count} of order $j$, using smooth non-negative majorants of the characteristic functions of $[-A,A]$ and $[1/2,1]$. This proves the bound for $N=M$ and hence also for $M\leq N\leq2M$.

For $N>2M$ consider the intersection of the $k$ arcs for a given tuple. If it contains a point $t$, then after replacing $N$ by $M$ it contains the arc of radius $A/(2M)$ about $t$. The original intersection has measure at most $2A/N$. Comparison term by term proves~\eqref{eq:short segment} for $M>A$, and bounded $M$ is immediate.

Summing the $L^k$ norms over dyadic intervals by Minkowski's inequality gives
    \[
    \left\|\sum_{n\leq\delta N}\bd1_{\{\|\alpha n^\theta-t\|\leq\frac{A}{N}\}}\right\|_{L^k([0,1])} \ll_A \delta^{\frac{1}{k}} \qquad (0<\delta\leq1).
    \]
Thus by H\"older's inequality the contribution from tuples with some $n_j\leq\delta N$ to the unweighted count on $[1,N]$ is $O(\delta^{1/k})$. For non-negative $f_j$ we may bound the characteristic function of $(\delta,1]$ from above and below by smooth weights with integrals arbitrarily close to $1-\delta$. Applying~\eqref{eq:volume} and letting $\delta$ tend to zero gives~\eqref{eq:correlations} for the tests~\eqref{eq:correlation test}. By linearity this also holds for arbitrary smooth compactly supported $f_j$.

Finally, for each fixed compact box we can choose a non-negative test of the form~\eqref{eq:correlation test} majorising its characteristic function, so the normalised counts on such a box are bounded. Taking $f_k$ to be an approximate identity at zero gives the assertion for products of smooth functions in the $k-1$ variables, by uniform convergence on a common compact support. Finite sums of these products approximate every continuous compactly supported function uniformly, again with supports in a fixed box. This proves the lemma.
\end{proof}

\section{Oscillatory integrals}
\label{sec:oscillation}

We now fix a single order $k$. For $k\geq3$ we assume that
    \begin{equation}
    \label{eq:basic Theta}
    \Theta > 2k-1-\frac{1}{k(2k+1)} \qquad (k\geq3).
    \end{equation}
For $k=2$ we shall only need $\Theta>4$. In the proof of Theorem~\ref{thm:main} we shall have $\Theta>2k-1$ for $k\geq9$ and $\Theta>2k-1+0.01k$ for $k\geq14$. We indicate where these additional inequalities enter.

\subsection{Counting at a fixed point}

To prove~\eqref{eq:moment reduction} we use the Fej\'er kernel
    \[
    K_J(u) \coloneqq \frac{1}{J}\left|\sum_{j=1}^J e(ju)\right|^2 = \sum_{|h|<J}\left(1-\frac{|h|}{J}\right)e(hu).
    \]
Take $J\coloneqq2H+2$. Its Fourier coefficients are at least $1/2$ for $|h|\leq H$, and
    \[
    K_J(u) \ll H E(u).
    \]
Given $A>0$, let $\psi$ be a non-negative triangular function supported on $[-1,1]$ whose Fourier transform is non-negative everywhere and at least one on $[-A,A]$. This is possible by taking a sufficiently small support and a sufficiently large multiple. Write $\Psi(\bd y)\coloneqq\prod_i(\psi(y_i/R^{a_i})/R^{a_i})$. For conditions $|\CS_i(t)-z_i|\leq A/R^{a_i}$, the number of tuples is bounded above by
    \[
    2^k\int_{\RR^m}\Psi(\bd y)e(-\bd y\cdot\bd z)\left(\sum_\ell K_J\left(\bd y\cdot V_m\left(\frac{\ell+t}{R}\right)\right)\right)^k\,d\bd y,
    \]
as is seen by expansion. Taking absolute values proves the assertion. This argument works with any set of vectors in place of the $V_m((\ell+t)/R)$.

\subsection{Sorting the integrals according to size}

Put $\gamma\coloneqq0$ if $\Theta>2k-1$ and $\gamma\coloneqq1/8$ otherwise. In the first case put $\CT_0\coloneqq\CT$. In the second case let $\CT_\gamma$ be defined in the same way as $\CT$, restricting the supremum to intervals on which
    \begin{equation}
    \label{eq:small curvature}
    |\CS_2(t)| \leq 2R^{1-\gamma}.
    \end{equation}
We take the supremum to be zero if there is no such interval. For $3\leq k\leq8$ and $\Theta\leq2k-1$ we show in Lemma~\ref{lem:stationary} that it suffices to establish~\eqref{eq:absolute sum} with $\CT_\gamma$ in place of $\CT$. For $k\geq9$ we shall use only $\gamma=0$.

We record a simple observation about zeros which we use several times. On an interval where the affine functions $L_j$ are positive, a function
    \[
    \sum_{i=1}^m P_i(x)\prod_{j=1}^n L_j(x)^{\beta_{ij}}
    \]
with real exponents and polynomial coefficients has a bounded number of zeros unless it vanishes identically. The bound depends only on $m,n$ and the degrees. Indeed, divide by the first product and differentiate sufficiently many times to annihilate $P_1$. Clearing denominators leaves at most $m-1$ products, with polynomial coefficients of bounded degree. Induction and Rolle's theorem give the result, the case of an identically vanishing derivative following from the polynomial case.

Divide the positive values of $\CT_\gamma$ into the ranges
    \begin{equation}
    \label{eq:dyadic b}
    \frac{1}{2R^b} < \CT_\gamma \leq \frac{1}{R^b}, \qquad R^b = 2^j, \quad j \geq 0.
    \end{equation}
For every tuple in~\eqref{eq:dyadic b} and every fixed integer $1\leq m<\Theta$, there is a point $t_0$ satisfying~\eqref{eq:small derivatives}, and also~\eqref{eq:small curvature} when $\gamma>0$. Indeed, take an admissible interval giving an integral of modulus greater than $1/(2R^b)$. Subdivide it at the zeros of $\phi''$ and at crossings of $|\phi^{(i)}|=(AR^b)^i$ for $1\leq i\leq m$, ignoring identical equalities. There are boundedly many pieces. If the asserted point did not exist with the constants corresponding to $A$, on each piece some derivative would have modulus at least its threshold. The van der Corput integral estimate bounds the integral on that piece by $O_m(1/(AR^b))$. Here the first derivative is monotone. For completeness, the first derivative bound follows by integration by parts, and the bound of order $i\geq2$ follows by induction on removing the interval where $|\phi^{(i-1)}|\leq(AR^b)^{i-1}$, of length at most $2/(AR^b)$. Taking $A$ sufficiently large and using~\eqref{eq:derivative sums} proves the assertion.

Suppose that, for every tuple in~\eqref{eq:dyadic b}, at one of $O(R^a)$ fixed points $t$ we have $\CS_i(t)\ll1/R^{a_i}$ for $1\leq i\leq m$. If the corresponding moment has exponent $g$ as in~\eqref{eq:rectangular moments}, then by~\eqref{eq:moment reduction} the contribution of this range to~\eqref{eq:absolute sum} with $\CT_\gamma$ is
    \[
    \ll \frac{R^a(RH)^k}{R^{k+b}}R^{\varepsilon-g} \ll R^{k-b-g+a+\varepsilon+O_k(\tau)}.
    \]
We may enlarge each width by a factor $R^{O_k(\tau)}$ by covering with translates of the original box. Hence it suffices to have
    \begin{equation}
    \label{eq:gain}
    b+g-a > k
    \end{equation}
with a fixed positive margin. We choose $\tau$ and $\varepsilon$ sufficiently small after fixing these margins. There are $O_k(\log R)$ ranges to consider, since the total contribution for $b>k+0.01$ is $O(R^{k\tau-0.01})$.

\subsection{The two extreme ranges}

For $b\leq0.01$ use~\eqref{eq:small derivatives} with $m=k$. Inverting the Vandermonde matrix in $1/u_j(t_0)$ gives
    \[
    |h_i|\prod_{j\neq i}|u_i(t_0)-u_j(t_0)| \ll R^{k(1+b)-\Theta}.
    \]
Indeed, take the combination of the $k$ sums given by the coefficients of $\prod_{j\neq i}(X-1/u_j(t_0))$. Write $\delta\coloneqq\max(0,2k-1-\Theta)$ and $\sigma\coloneqq0.01k+\delta$. Since each gap is at least $1/R$, we have $|h_i|\ll R^\sigma$. If $h_i\neq0$, all levels lie within $O(R^\sigma)$ of $\ell_i$. For $3\leq k\leq13$ this gives $O(R^{1+(2k-1)\sigma})=o(R^k)$ tuples. For $k=2$, or for $k\geq14$ with $\Theta>2k-1+0.01k$, we already have $|h_i|\ll R^{2k-1+0.01k-\Theta}=o(1)$ for every $i$, so there are no such tuples.

Fix $0<\rho\leq0.01$ and suppose next that $k-2+\rho<b\leq k+0.01$. By~\eqref{eq:derivative recurrence},~\eqref{eq:small derivatives} and the trivial bound $\CS_i(t)\ll H$ we have
    \[
    \CS_1(0) \ll R^\tau, \qquad \CS_2(0) \ll R^{v+\tau}, \qquad
    v \coloneqq \max(0,\min(1-\gamma,2(1+b)-\Theta)).
    \]
For fixed levels and $h_3,\ldots,h_k$, the determinant of the coefficients of $h_1,h_2$ in these two sums has modulus $\asymp|\ell_1-\ell_2|/R$. Eliminating $h_1$ leaves $O(R^{1+v+\tau}/|\ell_1-\ell_2|)$ choices for $h_2$ and then $O(R^\tau)$ choices for $h_1$. Summing over the gap, the number of tuples is
    \[
    \ll R^{2k-2+v+O_k(\tau)}\log R.
    \]
This suffices since
    \[
    b+2-v-k \geq \min\left(\rho,\frac{\Theta-(2k-1)+\gamma}{2}\right) > 0.
    \]
In particular this completes the estimate at order two. For higher orders it remains to consider
    \begin{equation}
    \label{eq:intermediate}
    0.01 < b \leq k-2+\rho.
    \end{equation}

\subsection{Ordinary stationary points}

It remains to justify the restriction~\eqref{eq:small curvature} when $\Theta\leq2k-1$. We use the following estimate of Heath-Brown~\cite[Theorem~1]{HB17}.

\begin{theorem}[Heath-Brown]
\label{thm:derivative}
Let $r\geq3$, put $D\coloneqq r(r-1)$ and let $g$ be a real $C^r$ function on an interval of length $X\geq1$ with $|g^{(r)}(x)|\asymp\lambda>0$. Then, summing over the integers in the interval,
    \[
    \sum_n e(g(n)) \ll_{r,\varepsilon} X^\varepsilon\left(X\lambda^{\frac{1}{D}}+X^{1-\frac{1}{D}}+\frac{X^{1-\frac{2}{D}}}{\lambda^{\frac{2}{rD}}}\right),
    \]
where the implied constant may also depend on the constants in $\asymp$.
\end{theorem}

We have stated the estimate on an arbitrary interval. One may separate the first integer and translate it to zero in the remaining sum, changing the sign of the phase if necessary.

\begin{lemma}
\label{lem:stationary}
Suppose that $3\leq k\leq8$, that~\eqref{eq:basic Theta} holds and that $\Theta\leq2k-1$. For sufficiently small $\tau>0$ we have
    \[
    \CE_k(N) \ll \frac{1}{R^k}\sum_{\bd\ell}^*\sum_{0<|\bd h|\leq H}\CT_{\frac{1}{8}}(\bd\ell,\bd h)+o(1).
    \]
\end{lemma}

\begin{proof}
Put $T\coloneqq NR$, $L\coloneqq1/R^{1/8}$ and $\delta\coloneqq2k-1-\Theta$. In~\eqref{eq:poisson} fix the distinct differences $\ell_i-\ell_k$, including zero for $i=k$, and put
    \[
    v_i \coloneqq \frac{\ell_i-\ell_k}{R}, \qquad \xi_i \coloneqq \frac{h_i}{R}, \qquad y \coloneqq \frac{\ell_k+t}{R}.
    \]
Summing over $\ell_k$ unfolds the integral. The summand for these differences and frequencies becomes
    \begin{equation}
    \label{eq:unfolded}
    \frac{1}{R^{k-1}}\int a(y,\bd\xi)e(Tf(y,\bd\xi))\,dy,
    \end{equation}
where
    \[
    a(y,\bd\xi) \coloneqq \prod_i a_i(y+v_i,\xi_i), \qquad f(y,\bd\xi) \coloneqq \sum_i\xi_i(y+v_i)^\Theta.
    \]
We work on a fixed compact range of the $y+v_i$ in $(0,\infty)$ containing the supports in its interior. Notice that $f_{yy}=\Theta(\Theta-1)\CS_2(t)/R$. Separate the part with small curvature by a smooth cutoff equal to one for $|f_{yy}|\leq \Theta(\Theta-1)L$ and zero for $|f_{yy}|\geq2\Theta(\Theta-1)L$. The observation on zeros applied to $f_{yyy}$ gives a bounded number of intervals of monotonicity of $f_{yy}$. Thus the cutoff has bounded variation and its support is contained in a bounded union of intervals satisfying~\eqref{eq:small curvature}. Returning to the original intervals and integrating by parts, this contribution is bounded by the sum in the lemma. We treat the complementary part in~\eqref{eq:unfolded} before taking absolute values.

\subsubsection*{Stationary phase}

Use a smooth dyadic partition on $|f_{yy}|\asymp U$, where $L\ll U\ll R^\tau$. Denote the resulting cutoff, including the complementary factor, by $\chi_U(f_{yy})$. Its derivatives of order $j$ in its argument are $O_j(1/U^j)$. For each piece the integral in~\eqref{eq:unfolded}, without the normalising factor, equals
    \begin{equation}
    \label{eq:stationary phase}
    \frac{1}{\sqrt T}\sum_{y_*}\frac{a(y_*,\bd\xi)\chi_U(f_{yy}(y_*,\bd\xi))}{\sqrt{|f_{yy}(y_*,\bd\xi)|}}e\left(TG(\bd\xi)+\frac{\sgn f_{yy}(y_*,\bd\xi)}{8}\right)+O\left(\frac{R^{O_k(\tau)}}{TU^3}\right),
    \end{equation}
where $f_y(y_*,\bd\xi)=0$ and $G(\bd\xi)\coloneqq f(y_*,\bd\xi)$ on the corresponding local branch. We sum only over roots on the support of the cutoff. Their number is bounded by the observation on zeros.

We give details of uniformity in this formula. Use a smooth partition into intervals of length $l\coloneqq c_1U/R^\tau$ where $c_1$ is sufficiently small. On a fixed enlargement of any interval meeting the support, the second derivative has constant sign and modulus $\asymp U$, since $f_{yyy}\ll R^\tau$. On rescaling this interval to unit length and dividing the phase function by $Ul^2$, its second derivative has modulus $\asymp1$ and its higher derivatives are bounded. The rescaled amplitude also has bounded derivatives by~\eqref{eq:amplitude}.

With parameter $\Lambda\coloneqq TUl^2$ the error on the unit interval is $O(1/\Lambda)$. Indeed, if there is no critical point on the enlargement, the rescaled first derivative is bounded away from zero on the support by the fixed margin, so we integrate by parts. Otherwise change variables to the signed square root of twice the absolute phase difference from the critical value. This change and its inverse have bounded derivatives by Taylor's formula with integral remainder. Subtract the value of the transformed amplitude at zero times a fixed smooth cutoff equal to one near zero. The remainder is a smooth multiple of the new variable and one integration by parts suffices. The constant term gives the Fresnel integral with error $O(1/\Lambda)$. We use a further fixed enlargement for this change of variables if the critical point is close to an endpoint.

Returning to the original variable gives an error $O(l/\Lambda)$ on each interval. Since there are $O(1/l)$ intervals, the total error is
    \[
    \ll \frac{1}{TUl^2} \ll \frac{R^{2\tau}}{TU^3}.
    \]
The partition sums to one at each critical point, giving~\eqref{eq:stationary phase}. After summing over $O(R^{k-1})$ difference vectors and all frequencies the errors contribute
    \[
    \ll R^{k-\Theta-1+\frac{3}{8}+\varepsilon+O_k(\tau)} = o(1).
    \]

\subsubsection*{Derivatives of the stationary value}

Take $r\coloneqq2k+1$ and $D\coloneqq r(r-1)$. Differentiating the critical point equation gives
    \[
    G_{ii} = -\frac{\Theta^2(y_*+v_i)^{2\Theta-2}}{f_{yy}(y_*,\bd\xi)}.
    \]
Since $G$ is locally homogeneous of degree one, differentiating $G_{ii}(s\bd\xi)=G_{ii}(\bd\xi)/s$ at $s=1$ gives
    \[
    \mathrm{D}^rG(\bd\xi)[\bd\xi,\ldots,\bd\xi,\bd e_i,\bd e_i] = (-1)^{r-2}(r-2)!\,G_{ii},
    \]
where $\bd e_i$ is the $i$th coordinate vector. Consequently, for some primitive integer vector $\bd w$ in a fixed finite set,
    \begin{equation}
    \label{eq:direction}
    \frac{1}{UR^{(r-2)\tau}} \ll |\partial_{\bd w}^rG| \ll \frac{R^{O_k(\tau)}}{U^{2r-3}}.
    \end{equation}
Indeed $|G_{ii}|\asymp1/U$ and $|\bd\xi|\ll R^\tau$. The coefficients of the homogeneous polynomial $\mathrm{D}^rG[\bd x,\ldots,\bd x]$ are bounded by a constant times the largest of its values in modulus on $\{0,\ldots,r\}^k$, by polynomial interpolation. We may divide each non-zero vector by its common divisor. For the upper bound apply
    \[
    \partial_{\bd w}-\frac{\partial_{\bd w}f_y}{f_{yy}}\partial_y
    \]
successively to the formula $\partial_{\bd w}^2G=-(\partial_{\bd w}f_y)^2/f_{yy}$ at the critical point. Each differentiation introduces at most two further powers of the reciprocal curvature.

\subsubsection*{Summation over the frequencies}

Choose the first direction in a fixed ordering for which the lower bound in~\eqref{eq:direction} holds with a sufficiently small fixed constant. On each line $\bh=\bd h_0+n\bd w$ we split the selected roots into intervals on which the sign and dyadic size of $\partial_{\bw}^rG$ are fixed. We claim that $O_{k,\Theta}(\log R)$ intervals per line suffice, counting branches separately.

To see this, write $f_y=A(y)+(n/R)B(y)$. On a selected branch $B(y_*)\neq0$, since otherwise the critical point would be locally constant along the line, making the stationary value affine there. Thus we may parametrise the line by
    \[
    n = -\frac{RA(y)}{B(y)}, \qquad \frac{dn}{dy} = -\frac{Rf_{yy}}{B(y)}.
    \]
Split at zeros of the denominators and of $dn/dy$. After substitution and clearing denominators, all comparisons in the selection of the direction, the bounds on the frequencies and curvature and each derivative threshold involve functions of the type considered above. Identical equalities are resolved by the ordering. We can also split at extrema of the curvature along the branch, imposing the support conditions only through fixed surrounding intervals and leaving the smooth weights in the sum. We retain isolated admissible points as singletons. This proves the claim. On each interval the supremum plus total variation of the weight in~\eqref{eq:stationary phase}, excluding $1/\sqrt T$, is $O(R^{O_k(\tau)}/\sqrt U)$ by monotonicity of $y$ and of the curvature and by~\eqref{eq:amplitude}.

For each difference vector the number of these intervals is $O(R^{k-1+O_k(\tau)}\log R)$, by projecting along each fixed direction. The total number of integers in them, with multiplicity, is
    \[
    \ll R^{k+O_k(\tau)}U.
    \]
Indeed, use a grid in $y$ of mesh $U/R^\tau$ with $O(R^\tau/U)$ points. At the point nearest a critical point we have $|f_y|\ll U^2$, since $|f_{yy}|\ll U$ throughout the move. For fixed $h_2,\ldots,h_k$ this leaves $O(1+RU^2)=O(RU^2)$ choices for $h_1$, and the root multiplicity is bounded.

In Theorem~\ref{thm:derivative} the parameter for $TG((\bd h_0+n\bd w)/R)$ satisfies
    \[
    \frac{1}{R^{1+\delta+O_k(\tau)}U} \ll \lambda \ll \frac{R^{O_k(\tau)}}{R^{1+\delta}U^{2r-3}}.
    \]
Apply Theorem~\ref{thm:derivative} and partial summation on each interval. Writing $X$ for the number of integers in each interval, we use $\sum X^a\leq(\sum X)^a(\sum1)^{1-a}$ for $0<a\leq1$. Singletons are covered by the second term of the estimate. Thus the sum of the main terms of~\eqref{eq:stationary phase} over the frequencies is
    \[
    \ll \frac{R^{k+\varepsilon+O_k(\tau)}\sqrt U}{\sqrt T}
    \left(\left(\frac{1}{R^{1+\delta}U^{2r-3}}\right)^{\frac{1}{D}}+
    \left(\frac{1}{RU}\right)^{\frac{1}{D}}+
    \frac{(R^{1+\delta}U)^{\frac{2}{rD}}}{(RU)^{\frac{2}{D}}}\right).
    \]
The net powers of $U$ are $1/2-(2r-3)/D$, $1/2-1/D$ and $1/2-2/r^2$, respectively. All three are positive since $r\geq7$. Summing over $U$ and the difference vectors, with the factor in~\eqref{eq:unfolded}, gives
    \[
    \ll R^{\frac{\delta}{2}-\frac{1}{D}+\varepsilon+O_k(\tau)} = o(1),
    \]
since~\eqref{eq:basic Theta} gives $\delta<2/D$. This proves the lemma.
\end{proof}

\section{Deduction of the main theorem}
\label{sec:range}

We now assume Propositions~\ref{prop:rectangular} and~\ref{prop:auxiliary}. By Lemmas~\ref{lem:weights} and~\ref{lem:stationary} and the estimates in Section~\ref{sec:oscillation}, it suffices to verify~\eqref{eq:gain} in the range~\eqref{eq:intermediate}. We shall do so at each order $k\geq3$ under the assumption
    \begin{equation}
    \label{eq:target range}
    \Theta > P_k \quad (3\leq k\leq8), \qquad \Theta \geq P_k \quad (k\geq9),
    \end{equation}
where
    \[
    P_k \coloneqq
    \begin{cases}
    \displaystyle 2k-1-\frac{1}{k(2k+1)} & \text{if} \ 3\leq k\leq8, \\[6pt]
    \displaystyle \frac{3}{4}k^{\frac{3}{2}} & \text{if} \ k\geq9.
    \end{cases}
    \]
These assumptions imply the corresponding ones at all lower orders.

We first record how much precision is lost in moving the point $t_0$ of~\eqref{eq:small derivatives} to a fixed grid. If $|t-t_0|\leq1/R^a$, then by~\eqref{eq:derivative recurrence} the Taylor term of degree $j$ for $\CS_i(t)$ is
    \begin{equation}
    \label{eq:taylor}
    \ll R^{i(1+b)-\Theta+j(b-a)} \qquad (i+j<\Theta).
    \end{equation}
The remainder starting at degree $j$ is $O(R^{1+\tau-j(1+a)})$, by the trivial bound $\CS_{i+j}\ll H$. We take sufficiently many derivatives at the common point whenever we use~\eqref{eq:taylor}. A grid of mesh $1/R^a$ has $O(R^a)$ points. When $a=0$ we simply take $t=0$.

\subsection{The rectangular estimates}

Suppose that $3\leq k\leq13$. Write $g_2,g_3(v),g_4$ for the three exponents in Proposition~\ref{prop:rectangular}, in the order given there. We proceed from larger to smaller values of $b$. Each time a further sum becomes bounded at $t_0$, the recurrence allows us to retain another condition at a fixed point.

\subsubsection*{Two sums}

For $b>(\Theta-3)/3$ the bound for $\CS_3(t_0)$ in~\eqref{eq:small derivatives} grows with $R$. We choose the mesh so that the resulting error in $\CS_1$ is at most $O(R^\tau/R^{1.70})$. Take
    \[
    a \coloneqq \min\left(0.35,b-\frac{\Theta-2}{3}+0.35\right).
    \]
Thus $1/60<a\leq0.35$. If $a<0.35$, then $3(1+b)-\Theta=3a-0.05\leq0.30+2a$. At $a=0.35$ we have $0.30+2a=1$. Hence by~\eqref{eq:small derivatives} and the trivial bound,
    \[
    \CS_3(t_0) \ll R^{0.30+2a+\tau}.
    \]
This bound persists throughout the move to the grid point since $\CS_3'(t)\ll R^\tau$ by~\eqref{eq:derivative recurrence}. Since $2(1+b)-\Theta\leq-0.93$ by~\eqref{eq:intermediate} and~\eqref{eq:target range}, two applications of the recurrence give
    \begin{align*}
    \CS_2(t) &\ll R^{-0.93}+R^{-0.70+a+\tau} \ll R^{-0.35+\tau}, \\
    \CS_1(t) &\ll R^{1+b-\Theta}+R^{-1.93-a}+R^{-1.70+\tau} \ll R^{-1.70+\tau}.
    \end{align*}
This gives the first box. As $b-a\geq(\Theta-2)/3-0.35$, it suffices to check
    \begin{equation}
    \label{eq:two margins}
    \frac{P_k-2}{3}-0.35+g_2-k > 0.
    \end{equation}

\subsubsection*{Three sums}

For $(\Theta-4)/4<b\leq(\Theta-3)/3$ put $v\coloneqq\max(0,\Theta-3-4b)$. Thus $0\leq v<1$. Combining~\eqref{eq:small derivatives} at $t_0$ with the trivial bound for $\CS_4$, and using $\CS_4'(t)\ll R^\tau$, gives $\CS_4(t)\ll R^{1-v+\tau}$ on $[0,1]$. At $t_0$ the exponents in~\eqref{eq:small derivatives} for the third, second and first sums are at most $-v,-1,-2$, respectively. Indeed, $3(1+b)\leq \Theta$, and if $v>0$ we have $3(1+b)-\Theta=-v-b$. Integrating~\eqref{eq:derivative recurrence} gives
    \[
    \CS_3(0) \ll \frac{R^\tau}{R^v}, \qquad \CS_2(0) \ll \frac{R^\tau}{R}, \qquad \CS_1(0) \ll \frac{R^\tau}{R^2}.
    \]
We may now use the second box. Since $b\geq(\Theta-3-v)/4$, the required inequality is
    \begin{equation}
    \label{eq:three margin}
    \frac{P_k-3-v}{4}+g_3(v)-k > 0.
    \end{equation}
The left side is non-increasing in $v$, so we may take $v=1$. Substitution gives the following lower bounds for the left sides of~\eqref{eq:two margins} and~\eqref{eq:three margin}.
    \[
    \begin{array}{c|cc}
    k & \text{Two sums} & \text{Three sums} \\ \hline
    3 \leq k \leq 7 & 0.153 & 0.051 \\
    8 & 0.030 & 0.003 \\
    9 \leq k \leq 13 & 0.783 & 0.042
    \end{array}
    \]
For $k=8$ the gain $v/4$ in $g_3(v)$ exactly offsets the loss $v/4$ in the lower bound for $b$. The left side of~\eqref{eq:three margin} is then $0.005-1/544$ for every $v$. In the last row one may use $20.25,23.71,27.36,31.17,35.15$ as lower bounds for $P_k$, respectively.

\subsubsection*{Four sums}

For $b\leq(\Theta-4)/4$ the fourth sum is $O(R^\tau)$ on $[0,1]$ and the preceding sums are $O(R^\tau/R)$ at zero. The third box therefore suffices for $b>k-g_4+\rho$. This completes the proof at orders three and four, since then $g_4=k$ and $b>0.01$.

For $5\leq k\leq7$ and $b\leq k-g_4+\rho$ we use the same four sums on a finer grid. Take $a\coloneqq b-\rho$, with $0<\rho<0.01$. Since $g_4=2+k/2$, we have
    \[
    4(1+b)+2+2\rho \leq 2k-2+6\rho < P_k.
    \]
By~\eqref{eq:taylor} the terms of degrees zero through two are $O(1/R^2)$ and the remainder is $O(R^\tau/R^2)$. Proposition~\ref{prop:auxiliary} with $d=3$ and $m=4$ gives the exponent $7$ at order $q_3=7$. By H\"older's inequality this gives $g=k$ at order $k$, so~\eqref{eq:gain} holds with margin $\rho$.

\subsection{The number of auxiliary power sums}

Let $k\geq8$. We still have to treat
    \[
    0.01 < b \leq
    \begin{cases}
    k-g_4+\rho & \text{if} \ 8\leq k\leq13, \\
    k-2+\rho & \text{if} \ k\geq14.
    \end{cases}
    \]
We shall choose the mesh according to the loss in the moment estimate. If the exponent is $g=k-L$, then $a=b-L-\rho$ gives exactly the margin $\rho$ in~\eqref{eq:gain}. The finer the grid, the more sums we can control. In turn, the more sums we control, the smaller the loss $L$ in the moment estimate.

Choose $D$ and $\lambda$ by
    \[
    q_{D-1} < k \leq q_D, \qquad \lambda \coloneqq \frac{k-q_{D-1}}{D}.
    \]
Thus $D\geq4$ and $k=(1-\lambda)q_{D-1}+\lambda q_D$. Throughout the remaining argument $\Theta>2D$. For $2\leq m\leq D$ we allow the last sum a factor $\sqrt R$ more in width than the preceding ones. Put
    \[
    L_m \coloneqq T_{D-m}+\lambda\left(D+\frac{3}{2}-m\right).
    \]
We claim that
    \begin{equation}
    \label{eq:interpolated}
    \CM_{m,k}\left(D-1,\ldots,D-1,D-\frac{3}{2}\right) \ll_\varepsilon R^{\varepsilon-k+L_m}.
    \end{equation}
Indeed, at order $q_{D-1}$ the loss from the exponent $q_{D-1}$ is $T_{D-m}$ by Proposition~\ref{prop:auxiliary}, since the box can be covered by translates of the smaller cube with bounded overlap. At order $q_D$ we enclose the box in the full cube, losing a factor $\sqrt R$ in the mean. Interpolating by H\"older's inequality gives the loss
    \[
    (1-\lambda)T_{D-m}+\lambda\left(T_{D+1-m}+\frac{1}{2}\right) = L_m.
    \]
When we can use all $D+1$ sums we need no auxiliary powers. In this case Proposition~\ref{prop:auxiliary} and H\"older's inequality give
    \begin{equation}
    \label{eq:full moment}
    \CM_{D+1,k}(D-1) \ll_\varepsilon R^{\varepsilon-k}.
    \end{equation}

\subsubsection*{Choice of the grid}

For~\eqref{eq:interpolated} we wish to arrange that the Taylor remainder starting at degree two is $O(R^{1-D+\tau})$. This holds as soon as $2a\geq D-2$. We therefore put
    \[
    C_m \coloneqq L_m+\frac{D-2}{2} \qquad (2\leq m\leq D).
    \]
The $C_m$ decrease with $m$. Take the least $m$ for which $b>C_m+\rho$, starting at $m=4$ for $8\leq k\leq13$ and at $m=2$ for $k\geq14$. If there is no such $m\leq D$, take $m=D+1$.

Suppose first that $m\leq D$. Take $a\coloneqq b-L_m-\rho$. By the choice of $C_m$ we need only consider the constant and linear terms. For the last sum their respective bounds are
    \[
    \ll R^{m(1+b)-\Theta}, \qquad \ll \min\left(R^{m(1+b)-\Theta+L_m+\rho},R^{\tau-a}\right).
    \]
For each preceding sum the exponents in~\eqref{eq:taylor} decrease by at least $1+b$. Hence a sufficient condition for using~\eqref{eq:interpolated} on this grid is
    \begin{equation}
    \label{eq:grid sufficient}
    \Theta > m(1+b)+D-\frac{3}{2}+L_m+\rho.
    \end{equation}
When $a\geq D-3/2$, we can omit $L_m+\rho$ on the right. Indeed, the trivial bound for the linear term then suffices for the last sum, and the bound for $\CS_m(t_0)$ controls the linear term of $\CS_{m-1}$ by~\eqref{eq:derivative recurrence}. The same argument applies to all preceding sums.

For $m=D+1$ take $a\coloneqq b-\rho$. In this case it suffices to have
    \begin{equation}
    \label{eq:full grid}
    \Theta > (D+1)(1+b)+D-1+D\rho.
    \end{equation}
Indeed, the terms of degrees zero through $D-1$ in~\eqref{eq:taylor} are then $O(R^{1-D})$, and the remainder is $O(R^{1-D+\tau})$. We may thus apply~\eqref{eq:full moment}. In either case the choice of $a$ gives $b+g-a=k+\rho$.

\subsubsection*{Orders eight through thirteen}

For $m=4$ use $b\leq k-g_4+\rho$, and for $m>4$ use $b\leq C_{m-1}+\rho$. The following table gives the right sides of~\eqref{eq:grid sufficient} and~\eqref{eq:full grid} at these upper limits with $\rho=0$. The last numerical entry in each row corresponds to~\eqref{eq:full grid}.
    \[
    \renewcommand{\arraystretch}{1.35}
    \begin{array}{c|ccc}
    k & m = 4 & m = 5 & m = 6 \\ \hline
    8 & \frac{119}{8} & \frac{119}{8} & \text{--} \\[2pt]
    9 & \frac{215}{12} & \frac{67}{4} & \text{--} \\[2pt]
    10 & \frac{503}{24} & \frac{149}{8} & \text{--} \\[2pt]
    11 & 24 & \frac{41}{2} & \text{--} \\[2pt]
    12 & 29 & \frac{119}{5} & \frac{104}{5} \\[2pt]
    13 & \frac{67}{2} & \frac{133}{5} & \frac{113}{5}
    \end{array}
    \]
All entries are strictly less than $P_k$, so we may take $\rho>0$ sufficiently small. The equality of the two entries for $k=8$ explains our choice of the last width in~\eqref{eq:interpolated}. If we had allowed a factor $R^\sigma$ in place of $\sqrt R$, with $0\leq\sigma\leq1$, the two requirements at $\rho=0$ would have been $\Theta>(61-3\sigma)/4$ and $\Theta>(57+5\sigma)/4$. They agree at $\sigma=1/2$.

\subsubsection*{Larger orders}

For $k\geq14$ put
    \[
    B_m \coloneqq D-1+T_{D-m}+\lambda(D+1-m) \qquad (2\leq m\leq D).
    \]
For $b>B_m+\rho$ we have $a>D-1-\lambda/2\geq D-3/2$, so that we may use the weaker requirement following~\eqref{eq:grid sufficient}. We show that it suffices to have $\Theta>A_k$, where
    \begin{equation}
    \label{eq:precise threshold}
    A_k \coloneqq \max\left(3(k-1)-\lambda,\max_{4\leq m\leq D+1}\big(m(1+B_{m-1})-1\big)\right).
    \end{equation}
Since all inequalities on $\Theta$ are strict and there are only finitely many for fixed $k$, we check the upper limits with $\rho=0$ and then take $\rho$ sufficiently small.

For $m=2$ use $b\leq k-2$ and $B_2=k-1-\lambda$. The right side of~\eqref{eq:grid sufficient} is at most
    \[
    2(k-1)+B_2-\frac{1-\lambda}{2} \leq 3(k-1)-\lambda.
    \]
For $3\leq m\leq D+1$ we have $b\leq C_{m-1}$ and
    \[
    B_{m-1}-C_{m-1} = \frac{D-\lambda}{2}.
    \]
Consequently,
    \[
    m(1+b)+D-1 \leq m(1+B_{m-1})-1,
    \]
since $m(D-\lambda)/2\geq D$. For $m\geq4$ the right side is at most $A_k$. For $m=3$ the same conclusion for the left side follows from
    \[
    3(1+C_2)+D-1 = 3(k-1)-\lambda-\frac{D+\lambda-4}{2}.
    \]
This verifies~\eqref{eq:full grid} for $m=D+1$ and the weaker requirement for $m\leq D$. In the remaining case $3\leq m\leq D$ and $b\leq B_m$, the right side of~\eqref{eq:grid sufficient} is at most
    \[
    m(1+B_m)+B_m-\frac{1-\lambda}{2} \leq (m+1)(1+B_m)-1 \leq A_k.
    \]
This proves the assertion.

\subsection{The range of the exponent}

It remains to check $A_k<3k^{3/2}/4$ for $k\geq14$. For $14\leq k<50$, substitution in~\eqref{eq:precise threshold} gives the following strict upper bounds, which may be checked using only integers by squaring.
    \[
    \renewcommand{\arraystretch}{1.35}
    \begin{array}{c|cccccc}
    D & 5 & 6 & 7 & 8 & 9 & 10 \\ \hline
    k & 14\text{--}16 & 17\text{--}22 & 23\text{--}29 & 30\text{--}37 & 38\text{--}46 & 47\text{--}49 \\[1pt]
    \frac{A_k}{k^{\frac{3}{2}}} & 0.734 & 0.709 & 0.634 & 0.573 & 0.523 & 0.489
    \end{array}
    \]
For $k\geq50$ write $y\coloneqq\sqrt{2k}$ and $s\coloneqq D+\lambda+3/2$. Then
    \[
    y^2 = \left(D+\lambda-\frac{1}{2}\right)^2+2-\left(\lambda-\frac{1}{2}\right)^2,
    \]
so $s<y+2$ and $D<y+1/2$. Direct expansion gives
    \begin{equation}
    \label{eq:cubic}
    m(1+B_{m-1})-1 = \frac{m}{2}(s-m)^2+\left(D-\frac{1}{2}\left(\lambda-\frac{1}{2}\right)^2\right)m-1.
    \end{equation}
The cubic term on $[0,s]$ is largest at $s/3$. Thus the inner maximum in~\eqref{eq:precise threshold} is at most
    \[
    \frac{2}{27}(y+2)^3+\left(y+\frac{1}{2}\right)\left(y+\frac{3}{2}\right) \leq \frac{199}{800}y^3 < \frac{3}{4}k^{\frac{3}{2}},
    \]
where the middle inequality follows on dividing by $y^3$ and using $y\geq10$. The other entry is smaller than $3k$, which suffices. This proves~\eqref{eq:target range} as a sufficient condition and completes the deduction of Theorem~\ref{thm:main}.

We also record the more precise range given by the proof. For $k\geq14$ it suffices to have
    \[
    \Theta > \max(P_{13},A_{14},\ldots,A_k).
    \]
Indeed $A_k\geq3(k-1)-\lambda>2k-1+0.01k$ in this range, so all the preliminary inequalities used in Section~\ref{sec:oscillation} still hold. The maximum here is
    \[
    \frac{4\sqrt2}{27}k^{\frac{3}{2}}+\frac{14}{9}k+O(\sqrt k).
    \]
Indeed, $s=y+2+O(1/y)$. The smaller root of the quadratic obtained by differentiating~\eqref{eq:cubic} is $s/3+O(1)$ and gives the maximum for large $k$, since the endpoint values are $O(y^2)$. Rounding to an integer costs $O(y)$. The maximum is therefore $2s^3/27+ys/3+O(y)$, giving the stated expansion, which is unchanged on taking the maximum over the lower orders. In particular the largest requirement on $\Theta$ comes from about one third of the available coordinates. The order $k^{3/2}$ here reflects the cost of adjoining the missing sums and the precision required of the last derivative used in the count.

\section{Moments and auxiliary power sums}
\label{sec:cone moments}

The vector of the original powers together with the auxiliary powers need not parametrise a cone over the moment curve. We therefore deduce a moment estimate for a general curve from Theorem~\ref{thm:cone}.

\subsection{A moment estimate for a smooth curve}

For a cube $Q$ and $q\geq1$, write $\|G\|_{q,Q}$ for the $L^q$ norm with respect to normalised Lebesgue measure on $Q$.

\begin{lemma}
\label{lem:smooth moment}
Let $d\geq2$ and let $V$ be a $C^{d+1}$ map from a fixed compact interval to $\RR^{d+1}$ satisfying
    \[
    |\det(V(x),V'(x),\ldots,V^{(d)}(x))| \gg 1.
    \]
Let $\CX$ be a set of points in the interval separated by at least $c_1/R$ for some fixed $c_1>0$. Given any $\beta_x\in\RR$ for $x\in\CX$, put
    \[
    F(\bd y) \coloneqq \frac{1}{R}\sum_{x\in\CX}E(\bd y\cdot V(x)+\beta_x).
    \]
Then for $2\leq q\leq q_d$ and any cube $Q$ of side $X$, where $1\leq X\leq R^{d-1}$, we have
    \begin{equation}
    \label{eq:smooth moment}
    \|F\|_{q,Q} \ll_\varepsilon \frac{R^\varepsilon}{(RX)^{\frac{1}{d}}}.
    \end{equation}
The implied constant is uniform for a fixed upper bound on the $C^{d+1}$ norm and fixed lower bounds on the determinant in modulus and on $c_1$.
\end{lemma}

\begin{proof}
Put $P\coloneqq(RX)^{1/d}$, so $P\leq R$. For a subinterval $I$ write $N_I\coloneqq\#(\CX\cap I)$, let $F_I$ be the corresponding subsum of $F$, and put $M_I\coloneqq\sup_Q\|F_I\|_{q,Q}$, where $Q$ runs over all translates of the cube. Since $|V(x)|\gg1$ we may integrate in a suitable coordinate for each $x$ to obtain
    \begin{equation}
    \label{eq:first moment}
    \sup_Q\|F_I\|_{1,Q} \ll \frac{N_I\log(2R)}{R^2}.
    \end{equation}
We use the majorant
    \begin{equation}
    \label{eq:kernel majorant}
    E(u) \ll \frac{1}{R}\sum_{\substack{J\leq R \\ J\ \mathrm{dyadic}}}K_J(u).
    \end{equation}
Indeed, for $RE(u)\geq4$ take a dyadic $J\asymp RE(u)$ with $J\|u\|\leq1/4$. For the remaining $u$ use $K_1$.

The zero harmonics contribute $O(N_I\log(2R)/R^2)$ to the majorant for $F_I$. For each $J$ split the other harmonics according to sign and into intervals with $|h|\asymp M$ and ratio of endpoints at most $11/10$. There are $O(\log^2(2R))$ such blocks, counted with multiplicity. For one block and one $x$ the sum, including the factor $1/R^2$, is by partial summation
    \begin{equation}
    \label{eq:harmonic}
    \ll \frac{M}{R^2\max\{1,M\|\bd y\cdot V(x)+\beta_x\|\}}.
    \end{equation}
In particular the sum of the moduli over $x\in I$ is $O(F_I)$.

Take a small fixed $\delta>0$ and let $U$ be dyadic with $U\asymp R^\delta$. Partition the original interval into intervals of length comparable to $1/R^{2d\delta}$. For a parent $I=[a,a+l]$ write $x=a+ls$ and take as children $I'$ the intervals corresponding to the partition in Theorem~\ref{thm:cone}. Assign endpoints only once and stop subdividing when $Pl\leq U^2$. There are at most $2/\delta$ generations for sufficiently large $R$.

Consider one block on a parent with $Pl>U^2$. If $N_IM\leq R^2/P$, the supremum of its modulus is $O(1/P)$. By~\eqref{eq:first moment} its normalised $L^q$ norm is
    \[
    \ll \left(\frac{N_I\log(2R)}{R^2P^{q-1}}\right)^{\frac{1}{q}} \leq \frac{1}{P}\left(\frac{N_I\log(2R)}{R}\right)^{\frac{1}{q}}.
    \]
Otherwise $N_I\ll Rl$ by separation and hence $M\gg R/(Pl)$. We apply Theorem~\ref{thm:cone} to the sums on the children, denoted by $f_{I'}$.

To check the Fourier supports, multiply all the sums by a common Schwartz function adapted to $Q$, bounded below in modulus on $Q$ and with Fourier support in a ball of radius $c_2/X$ about zero. Such a function is obtained by translation and dilation from a fixed Schwartz function with sufficiently small Fourier support. Divide the frequencies by a signed multiple of $M$ so that the radial variable lies in $[3/5,9/10]$. Next apply the linear map sending $l^jV^{(j)}(a)$ to the $j$th standard vector, numbered from zero, for $0\leq j\leq d$. Its norm is $O(1/l^d)$ by the determinant hypothesis. Taylor's formula now gives frequencies within
    \[
    \ll l+\frac{c_2}{MXl^d} \ll \frac{1}{R^{2d\delta}}+\frac{c_2}{(Pl)^{d-1}}
    \]
of the required sectors. This is at most $c_d/U^d$ for sufficiently large $R$ and small $c_2$, since $Pl>U^2$ and $d\geq2$. The shifts $\beta_x$ affect only the coefficients.

By~\eqref{eq:harmonic},
    \[
    \sum_{I'}|f_{I'}|^2 \ll \sum_{I'}F_{I'}^2 \leq F_I\max_{I'}F_{I'}.
    \]
Thus Theorem~\ref{thm:cone} and H\"older's inequality give, for every $\xi>0$,
    \[
    \left\|\sum_{I'}f_{I'}\right\|_{q,Q} \ll_\xi U^\xi M_I^{\frac{1}{2}}\left(\sum_{I'}M_{I'}^q\right)^{\frac{1}{2q}}.
    \]
Here the Schwartz weight is removed by covering space by translates of $Q$ and summing the rapidly decreasing weights, which is the reason for taking the supremum over translates.

To see how the estimates combine, put $L_I\coloneqq PM_I(R/N_I)^{1/q}$ if $N_I>0$, and $L_I\coloneqq0$ otherwise. At a terminal interval $F_I\leq N_I/R\ll U^2/P$, so~\eqref{eq:first moment} gives $L_I\ll U^2\log(2R)$. At a non-terminal interval we have
    \[
    \sum_{I'}M_{I'}^q \leq \frac{\max_{I'}L_{I'}^q}{RP^q}\sum_{I'}N_{I'} = \frac{N_I}{RP^q}\max_{I'}L_{I'}^q.
    \]
Thus each block to which we applied Theorem~\ref{thm:cone} contributes $O_\xi(U^\xi\sqrt{L_I\max_{I'}L_{I'}})$ to the bound for $L_I$. Summing over the blocks and solving the resulting quadratic inequality in $\sqrt{L_I}$ gives
    \[
    L_I \ll_\xi (\log(2R))^6\left(1+U^{2\xi}\max_{I'}L_{I'}\right).
    \]
The zero harmonics are absorbed in the first term since $N_I\ll R$ and $P\leq R$. Iterating and summing over the initial intervals by the triangle inequality gives
    \[
    \|F\|_{q,Q} \ll_{\delta,\xi} \frac{R^{2d\delta+2\delta+4\xi+o(1)}}{P}.
    \]
Taking $\delta,\xi$ sufficiently small proves~\eqref{eq:smooth moment}.
\end{proof}

By covering with a bounded number of cubes,~\eqref{eq:smooth moment} also holds for $1\leq X\leq C_1R^{d-1}$ with any fixed $C_1>0$, allowing the implied constant to depend on $C_1$.

\subsection{Adjoining the auxiliary powers}

The extra coordinates allow us to apply Lemma~\ref{lem:smooth moment} in dimension $d+1$. We choose them so that the resulting function is periodic in each new variable. To recover the original moment we integrate near the multiples of these periods.

\begin{proof}[Proof of Proposition~\ref{prop:auxiliary}]
Put $r\coloneqq d+1-m$ and $X\coloneqq R^{d-1}$. Adjoin to $V_m(x)$ the $r$ coordinates
    \[
    \left(x-\frac{t}{R}\right)^a \qquad (0\leq a<r).
    \]
The change from the monomials $1,x,\ldots,x^{r-1}$ is triangular with diagonal entries one. Since $\Theta>d+1$, all the exponents $\Theta-1,\ldots,\Theta-m,0,\ldots,r-1$ are distinct. After extracting powers of $x$ from the determinant in Lemma~\ref{lem:smooth moment}, we are left with the falling factorials of these exponents of degrees zero through $d$. Their determinant is a non-zero Vandermonde determinant. Thus the hypotheses of the lemma hold uniformly in $t$ on a fixed compact subinterval of $(0,\infty)$ containing all the points $(\ell+t)/R$.

At these points the extended function is
    \[
    \widetilde F(\bd y,\bd z) \coloneqq \frac{1}{R}\sum_{cR\leq\ell\leq CR}E\left(\bd y\cdot V_m\left(\frac{\ell+t}{R}\right)+\sum_{a=0}^{r-1}z_a\frac{\ell^a}{R^a}\right).
    \]
Let $Q$ be any translate of $[-X,X]^m$. By Lemma~\ref{lem:smooth moment} the mean of $\widetilde F^{q_d}$ on $Q\times[-X,X]^r$ is $O_\varepsilon(R^{\varepsilon-q_d})$. If $r=0$ this proves the proposition.

For each $0\leq a<r$, restrict $z_a$ to lie within $1/R$ of a multiple of $R^a$. Since $\ell$ is an integer, the additional sum in the argument of $E$ then differs from an integer by $O(1/R)$, uniformly in $\ell$. As $E(u+v)\asymp E(u)$ for $|v|\ll1/R$, we obtain $\widetilde F(\bd y,\bd z)\gg F_m(\bd y)$. Since $X\geq R^a$, the proportion of $[-X,X]^r$ occupied by these $\bd z$ is
    \[
    \asymp \prod_{a=0}^{r-1}\frac{1}{R^{a+1}} = \frac{1}{R^{T_r}}.
    \]
Consequently,
    \[
    \frac{1}{\operatorname{vol}Q}\int_Q F_m(\bd y)^{q_d}\,d\bd y \ll \frac{R^{T_r}}{(2X)^{d+1}}\int_{Q\times[-X,X]^r}\widetilde F(\bd y,\bd z)^{q_d}\,d\bd y\,d\bd z \ll_\varepsilon R^{T_r-q_d+\varepsilon}.
    \qedhere
    \]
\end{proof}

\section{A third moment and rational points near a curve}
\label{sec:triples}

The first two rows of Proposition~\ref{prop:rectangular} require a third moment in just two of the variables. One side of the rectangle has bounded length, so we retain the different precisions of the two conditions obtained by Fourier expansion. The more precise condition will give the tangent to a curve, and hence a quadratic saving in the distance from the curve.

\subsection{The counting problem}

Fix $m\geq2$, $t\in[0,1]$ and all but the first two variables of $F_m$. Denote by $\CN$ the number of ordered triples of pairs $(\ell_j,h_j)$, with repetitions allowed and $|h_j|\leq R$, satisfying~\eqref{eq:triples} below. For every rectangle $Q$ of sides $R,1$ in the first two variables we have
    \begin{equation}
    \label{eq:reverse}
    \frac{1}{R}\int_Q F_m(\bd y)^3\,dy_1\,dy_2 \ll_{c_0} \frac{(\log(2R))^3}{R^6}\CN
    \end{equation}
for any fixed $c_0>0$. Indeed, apply~\eqref{eq:kernel majorant} to each factor and majorise the characteristic function of $Q$ by a non-negative Schwartz function of integral $O_{c_0}(R)$ with Fourier support in $[-c_0/R,c_0/R]\times[-c_0,c_0]$. The latter may be obtained by taking the squared modulus of a product of the cutoffs used in Lemma~\ref{lem:smooth moment}. Expand and take absolute values after integration. The Fourier support imposes the two conditions in~\eqref{eq:triples}. The fixed variables contribute only factors of modulus one, and for each $\ell$ the coefficient of each harmonic is $O(\log(2R)/R^2)$ including both normalisations.

\begin{lemma}
\label{lem:triples}
Let $\Theta>3$ and $t\in[0,1]$. Write $x_j\coloneqq(\ell_j+t)/R$ for $j=1,2,3$. For a sufficiently small fixed $c_0>0$ the number of ordered triples of integer pairs $(\ell_j,h_j)$ with $cR\leq\ell_j\leq CR$ and $|h_j|\leq R$ satisfying
    \begin{equation}
    \label{eq:triples}
    \left|\sum_{j=1}^3h_jx_j^{\Theta-1}\right| \leq \frac{c_0}{R}, \qquad \left|\sum_{j=1}^3h_jx_j^{\Theta-2}\right| \leq c_0
    \end{equation}
is $O_\varepsilon(R^{3+\varepsilon})$.
\end{lemma}

By~\eqref{eq:reverse} and Lemma~\ref{lem:triples} we thus have, for $\Theta>3$,
    \begin{equation}
    \label{eq:third moment}
    \frac{1}{R}\int_Q F_m(\bd y)^3\,dy_1\,dy_2 \ll_\varepsilon R^{\varepsilon-3},
    \end{equation}
uniformly in the position of $Q$ and in the remaining variables.

\subsection{Rational points near an arc}

We use the following consequence of Huxley's estimate~\cite{H94}, in the form recorded in~\cite[(1.1)]{Hua15}. For $f\in C^2(I)$ on an interval of bounded length, with $|f''|\asymp1$, the number of triples $(a,b,q)\in\ZZ^2\times\NN$ satisfying
    \[
    q \asymp M, \qquad \frac{b}{q} \in I, \qquad \left|f\left(\frac{b}{q}\right)-\frac{a}{q}\right| \leq \xi
    \]
is
    \begin{equation}
    \label{eq:rational points}
    \ll_\varepsilon M^\varepsilon(M+M^3\xi)
    \end{equation}
for $M\geq1$ and $\xi>0$. The constant is uniform for fixed curvature bounds and a fixed upper bound on the length, since we may extend the graph by the quadratic Taylor polynomials at the endpoints.

Indeed, Huxley's bound for primitive triples with $q\leq Q$ and error less than $\delta/Q$ is $O_\varepsilon(\delta^{1-\varepsilon}Q^2+Q)$ for $0<\delta\leq1/2$. Group the triples by their common divisor $g$ and take $Q\asymp M/g$ and $\delta\asymp\max(1/Q,Q\xi)$, with sufficiently large constants. When $\delta$ would exceed $1/2$ use the elementary bound $O(Q^2(1+Q\xi))$. In either case the contribution for each $g$ is $O_\varepsilon(Q^\varepsilon(Q+Q^3\xi))$. Summing over $g$ gives~\eqref{eq:rational points}.

\begin{proof}[Proof of Lemma~\ref{lem:triples}]
If two levels coincide, combine their frequencies. For two distinct levels at distance $D$ in the $x$ variable, elimination leaves $O(1+1/D)$ choices of the two combined frequencies. Splitting a frequency costs $O(R)$, and summing over the gap proves the assertion. If all three levels coincide there are $O(R^2)$ frequency triples per level.

We may now take the levels distinct. Order them so that the shorter gap comes first, reversing their order if necessary. Write
    \[
    (x_1,x_2,x_3) = x_1(1,1+zw,1+w), \qquad 0 < z \leq \frac{1}{2}.
    \]
Group the span $|x_3-x_1|$ and the shorter gap $|x_2-x_1|$ into dyadic ranges of sizes $D,\Delta$, respectively. Thus $|w|\asymp D$, $z\asymp\Delta/D$ and $1/R\ll\Delta\leq D\ll1$. Group $\max_j|h_j|$ similarly with size $M\geq1$, the zero vector being harmless. If $M\Delta$ is bounded, fix $h_2$ and solve for the two outer frequencies as above. The number of tuples is
    \[
    \ll R^3D\Delta\frac{M}{D} \ll R^3.
    \]
Henceforth $M\Delta$ exceeds a sufficiently large constant.

Put $n\coloneqq \Theta-2$. After dividing out the powers of $x_1$, subtraction of the two relations in~\eqref{eq:triples} gives
    \[
    h_3 = -h_2z\left(\frac{1+zw}{1+w}\right)^n+O\left(\frac{c_0}{D}\right).
    \]
Similarly $h_1=-h_2(1-z)(1+zw)^n+O(c_0/D)$. Thus $|h_2|\asymp M$, and on putting $a\coloneqq-h_1/h_2$ and $b\coloneqq-h_3/h_2$ we have
    \begin{align*}
    a &= A(z,w)+O\left(\frac{c_0}{MD}\right), & A(z,w) &\coloneqq (1-z)(1+zw)^n, \\
    b &= B(z,w)+O\left(\frac{c_0}{MD}\right), & B(z,w) &\coloneqq z\left(\frac{1+zw}{1+w}\right)^n.
    \end{align*}
In particular $a\asymp1$ and $b\asymp z$. The first inequality of~\eqref{eq:triples} gives the more precise relation
    \begin{equation}
    \label{eq:tangent}
    \left|a+(1+w)^{n+1}b-(1+zw)^{n+1}\right| \ll \frac{c_0}{MR}.
    \end{equation}
Also, by expanding the two powers about $x_1$ and eliminating the linear terms,
    \begin{equation}
    \label{eq:sum frequencies}
    \left|\sum_j h_j\right| \ll c_0+M\Delta D,
    \end{equation}
since the quadratic remainders cost $O(M\Delta^2+MzD^2)$.

\subsubsection*{Small gaps}

Fix a sufficiently small constant $\kappa>0$ and then take $c_0$ sufficiently small in terms of $\kappa$. If $M\Delta D\leq\kappa$,~\eqref{eq:sum frequencies} gives $\sum_jh_j=0$. Hence $a+b=1$ and~\eqref{eq:tangent} yields
    \[
    b = V(z,w)+O\left(\frac{1}{MRD}\right), \qquad V(z,w) \coloneqq \frac{(1+zw)^{n+1}-1}{(1+w)^{n+1}-1}.
    \]
Here $D\leq\kappa/(M\Delta)$ is small. Taylor expansion at $w=0$ gives, uniformly for $0<z\leq1/2$,
    \[
    V(z,w) = z+O(zD), \qquad \partial_w V(z,w) = -\frac{n}{2}z(1-z)+O(zD).
    \]
Indeed $V/z$ extends smoothly across $w=0$ and $z=0$, as is seen by dividing the numerator by $zw$ and the denominator by $w$. Thus $|\partial_w V|\asymp z$.

There are $O(M^2\Delta/D)$ frequency triples, since $|h_3|\ll M\Delta/D$ and $h_1$ is determined. For each of $O(RD)$ outer integer gaps there are $O(1+R\Delta D)$ choices for the shorter gap, since $|b-z|\ll\Delta+1/(MRD)$. With both gaps fixed, $w$ varies with $\ell_1$ at speed $\asymp D/R$ in modulus. The derivative estimate for $V$ gives $O(1+1/(M\Delta D))$ choices for $\ell_1$. Multiplication gives
    \[
    \ll \frac{MR}{D}+M\Delta R^2 \ll R^3.
    \]

\subsubsection*{The equation of the curve}

Suppose now that $M\Delta D>\kappa$. For fixed $z$ the point $(A,B)$ traces an arc as $w$ varies. We shall use its equation in two ways, first keeping $z$ fixed and then keeping the rational point $(a,b)$ fixed. Put
    \[
    G(a,b,z) \coloneqq \frac{(1-z)^{1+\frac{1}{n}}}{a^{\frac{1}{n}}}+\frac{z^{1+\frac{1}{n}}}{b^{\frac{1}{n}}}.
    \]
Direct substitution gives
    \[
    G(A,B,z) = \frac{1-z}{1+zw}+\frac{z(1+w)}{1+zw} = 1.
    \]
The tangent to this curve at $(A,B)$ is precisely the line occurring in~\eqref{eq:tangent}. Indeed,
    \[
    (G_a,G_b)(A,B,z) = -\frac{(1,(1+w)^{n+1})}{n(1+zw)^{n+1}}.
    \]
Along the segment from $(A,B)$ to $(a,b)$ we have $G_{aa}\asymp1$, $G_{bb}\asymp1/z$ and $G_{ab}=0$. By Taylor's formula and~\eqref{eq:tangent},
    \begin{equation}
    \label{eq:arc error}
    |G(a,b,z)-1| \ll \frac{1}{MR}+\frac{1}{zM^2D^2} \asymp \frac{1}{MR}+\frac{1}{M^2\Delta D} \eqqcolon \xi.
    \end{equation}
In particular the errors of order $1/(MD)$ in the individual coordinates enter only quadratically.

Let the reduced denominator of $z=(\ell_2-\ell_1)/(\ell_3-\ell_1)$ be of dyadic size $Q\ll RD$. For each $z$ there are $O(RD/Q)$ choices of the outer gap, which also determines the shorter gap.

Fix both gaps and the frequencies. To count the possible values of $\ell_1$, we use the full precision of~\eqref{eq:tangent}. Put
    \[
    P(w) \coloneqq a+(1+w)^{n+1}b-(1+zw)^{n+1},
    \]
so that $|P(w)|\ll1/(MR)$. We have
    \[
    P'(w) = (n+1)(1+w)^n\big(b-B(z,w)\big), \qquad
    B_w(z,w) = -\frac{nz(1-z)(1+zw)^{n-1}}{(1+w)^{n+1}}.
    \]
Since $1+w\asymp1$, $1+zw\asymp1$ and $0<z\leq1/2$, we have $-B_w(z,w)\asymp z$. Put $\eta\coloneqq\sqrt{z/(MR)}$. The condition $|b-B(z,w)|\leq\eta$ restricts $w$ to an interval of length $O(\eta/z)$. On each of the at most two remaining intervals, $P'$ has constant sign and $|P'|\gg\eta$, so the condition on $P$ restricts $w$ to an interval of length $O(1/(MR\eta))$. Both lengths are $O(1/\sqrt{MRz})$.

Since the outer gap is fixed, $w=(\ell_3-\ell_1)/(\ell_1+t)$ satisfies $|dw/d\ell_1|\asymp D/R$. Hence
    \[
    \#\{\text{admissible }\ell_1\} \ll 1+\frac{R}{D\sqrt{MRz}} \ll 1+\sqrt{\frac{R}{M\Delta D}} \ll \frac{R}{M\Delta},
    \]
where we used $z\asymp\Delta/D$, $M\leq R$ and $\Delta\leq D\ll1$. It remains to count the pairs consisting of $z$ and a frequency triple.

\subsubsection*{Small denominators}

Suppose that $Q\leq R\Delta D$. Fix $z$ and write $G(a,b,z)=1$ as $a=f(b)$. In the range $a\asymp1$, $b\asymp z$, both $|G_a|$ and $|G_b|$ are comparable to one. Thus~\eqref{eq:arc error} gives $|a-f(b)|\ll\xi$. Here we may enlarge the fixed bounds for $a$ slightly, since $\xi\ll_\kappa1/M$ and $M\Delta$ is sufficiently large. The graph is decreasing and
    \[
    f''(b) = -\frac{G_{aa}f'(b)^2+G_{bb}}{G_a} \asymp \frac{1}{z}.
    \]
Multiply the horizontal coordinate by the integer $\lceil1/\sqrt z\rceil$. The interval now has bounded length, the second derivative has modulus comparable to one, and $|h_2|$ is still an available denominator. The estimate~\eqref{eq:rational points} counts triples without a coprimality restriction, so the number of frequency triples is
    \[
    \ll_\varepsilon R^\varepsilon(M+M^3\xi) \ll_\varepsilon \frac{R^\varepsilon M}{\Delta D}.
    \]
There are $O(\Delta Q^2/D)$ possible fractions $z$, by spacing and positivity of the numerator. Thus, apart from a factor $O_\varepsilon(R^\varepsilon)$, the count is
    \[
    \ll \frac{\Delta Q^2}{D}\frac{M}{\Delta D}\frac{RD}{Q}\frac{R}{M\Delta} = \frac{R^2Q}{\Delta D} \leq R^3.
    \]

\subsubsection*{Large denominators}

For $Q>R\Delta D$ fix the frequencies first. There are $O_\kappa(M^3\Delta^2)$ choices by $|h_3|\ll M\Delta/D$ and~\eqref{eq:sum frequencies}. We now regard $G(a,b,z)$ as a function of $z$. It is strictly convex, and its partial derivative at the point of the arc is
    \[
    G_z(A,B,z) = \frac{n+1}{n}\frac{w}{1+zw}.
    \]
Since $G_{za}\ll1$ and $G_{zb}\ll1/z$ on the segment used above, we have
    \[
    G_z(a,b,z) = G_z(A,B,z)+O\left(\frac{c_0}{M\Delta}\right).
    \]
The error is $O(c_0D/\kappa)$, so $|G_z(a,b,z)|\gg D$. By convexity the conditions $|G-1|\ll\xi$ and $|G_z|\gg D$ restrict $z$ to at most two intervals of total length $O(\xi/D)$. Fraction spacing therefore gives $O(1+Q^2\xi/D)$ choices for $z$.

The total count in this case is
    \[
    \ll_\kappa M^3\Delta^2\left(1+\frac{Q^2\xi}{D}\right)\frac{RD}{Q}\frac{R}{M\Delta} \ll \frac{R^4\Delta D}{Q}+\frac{R^2Q}{D} \ll R^3,
    \]
using $R\Delta D<Q\ll RD$ and $M\leq R$. Summing the dyadic ranges proves the lemma.
\end{proof}

\section{Moments on rectangular boxes}
\label{sec:rectangular}

In this section we prove Proposition~\ref{prop:rectangular}. Write
    \[
    x \coloneqq \frac{\ell+t}{R}, \qquad f_{\bd y}(x) \coloneqq \bd y\cdot V_m(x), \qquad F(\bd y) \coloneqq F_m(\bd y) = \frac{1}{R}\sum_\ell E(f_{\bd y}(x)).
    \]
Here $2\leq m\leq4$. We write $A\lesssim B$ if $A\ll_\varepsilon R^\varepsilon B$ for every $\varepsilon>0$. For a given box $\CB=\CB(\bd a)$ put
    \[
    \langle G\rangle \coloneqq \frac{1}{\operatorname{vol}\CB}\int_{\RR^m}G(\bd y)\,d\bd y.
    \]
In particular, when restricting the integral to a subset of $\CB$ we still divide by the volume of $\CB$.

We have~\eqref{eq:third moment} in the first two variables. In the first three variables, with the fourth fixed if present, Lemma~\ref{lem:smooth moment} with $d=2$ gives
    \begin{equation}
    \label{eq:fourth moment}
    \frac{1}{X^3}\int_Q F(\bd y)^4\,dy_1\,dy_2\,dy_3 \lesssim \frac{1}{(RX)^2}
    \end{equation}
on every cube $Q$ of side $1\leq X\leq R$. We will combine these estimates with a pointwise bound on a short interval of levels in the square function estimate.

\subsection{The contribution near zero}

On any fixed cube about zero we claim that for $k\geq2$,
    \begin{equation}
    \label{eq:origin}
    \int_{|\bd y|\ll1} F(\bd y)^k\,d\bd y \lesssim \frac{1}{R^{\min\left(m,2+\frac{k-2}{m}\right)}}.
    \end{equation}
The region $|\bd y|\leq1/R$ contributes $O(1/R^m)$. For $|\bd y|\asymp T$ with $1/R\leq T\ll1$, we have
    \[
    F(\bd y) \lesssim \frac{1}{(RT)^{\frac{1}{m}}}.
    \]
Indeed, at each $x$ one of the first $m$ derivatives of $f_{\bd y}$ has modulus $\gg T$, by the Vandermonde determinant in the exponents, all of which are positive. Subdivide at the corresponding derivative thresholds as in Section~\ref{sec:oscillation}. Where $|f_{\bd y}^{(j)}|\gg T$, an interval on which $|f_{\bd y}-a|\leq\delta$ has length $O((\delta/T)^{1/j})$, by taking a divided difference at $j+1$ equally spaced points. There are boundedly many components and boundedly many integer targets $a$. Counting the levels in these intervals and summing over widths $\delta=2^i/R$ with weights $O(2^{-i})$ proves the assertion.

On the same region we have
    \[
    \int_{|\bd y|\asymp T} F(\bd y)^2\,d\bd y \lesssim \frac{T^{m-2}}{R^2}.
    \]
For two distinct levels the determinant of the change from $y_1,y_2$ to the two values of $f_{\bd y}$ has modulus $\asymp|\ell_1-\ell_2|/R$. The integral of the product of the two factors $E$ in these variables is $O((\log(2R)/R)^2)$ divided by this determinant. Summing over the gap and including the normalisation gives the asserted bound. For a repeated level, integration in $y_1$ alone gives a total of $O(T^{m-1}/R^2)$. Multiplying by the pointwise bound to the power $k-2$ and summing dyadically proves~\eqref{eq:origin}.

\subsection{Integer points near a curve}

We use the following estimate of Huxley and Sargos~\cite[Theorem~1]{HS95}.

\begin{theorem}[Huxley and Sargos]
\label{thm:integer points}
Let $j\geq2$ and let $f\in C^j(I)$ satisfy $|f^{(j)}|\asymp\lambda>0$ on an interval $I$ of length $L$. For $0<\delta<1/4$ we have
    \[
    \#\{n\in I\cap\ZZ:\|f(n)\|<\delta\} \ll L\lambda^{\frac{2}{j(j+1)}}+L\delta^{\frac{2}{j(j-1)}}+\left(\frac{\delta}{\lambda}\right)^{\frac{1}{j}}+1.
    \]
The implied constant depends only on $j$ and the constants in $\asymp$.
\end{theorem}

In the original statement the length $L$ is an integer at least two. For $L\geq2$ we may use two subintervals of length $\lfloor L\rfloor$ covering $I$, and for $L<2$ the last term suffices.

On an interval $I$ of length $l$ in the $x$ variable with $|f_{\bd y}''|\asymp V$ it follows that, for $1\leq M\leq R$,
    \begin{equation}
    \label{eq:short arc}
    \frac{1}{R^2}\sum_{x\in I}\frac{M}{\max\{1,M\|f_{\bd y}(x)\|\}} \lesssim \frac{M}{R}l\left(\frac{V}{R^2}\right)^{\frac{1}{3}}+\frac{1}{R}+\frac{\sqrt M}{R\sqrt V}.
    \end{equation}
Here and below the sum is over the levels with $x\in I$. Indeed, apply Theorem~\ref{thm:integer points} to $\ell\mapsto f_{\bd y}((\ell+t)/R)$ with $L=Rl$, $\lambda=V/R^2$ and widths $2^i/M$, multiplying by $M/(2^iR^2)$. For widths at least $1/4$ the elementary bound suffices. At $M=R$ the left side is the contribution of the interval to $F$. Similarly at order three, on an interval with $|f_{\bd y}'''|\asymp V$ the contribution to $F$ is
    \begin{equation}
    \label{eq:third derivative}
    \lesssim \left(\frac{V}{R^3}\right)^{\frac{1}{6}}+\frac{1}{R^{\frac{1}{3}}}+\frac{1}{(RV)^{\frac{1}{3}}}+\frac{1}{R}.
    \end{equation}

Write $|\bd y|\asymp T$ with $T$ larger than a sufficiently large fixed constant. Suppose that $\max_{j\leq n}|y_j|\asymp T$ and any remaining coefficients are bounded. For the derivative orders $i$ used below we have
    \begin{equation}
    \label{eq:sublevel}
    \operatorname{meas}\{x:|f_{\bd y}^{(i)}(x)|\leq V\} \ll \left(\frac{V}{T}\right)^{\frac{1}{n-1}} \qquad (0<V\leq T,\ n\geq2),
    \end{equation}
provided $\Theta-n>i-1$. Indeed the first $n$ consecutive derivatives beginning at $i$ form an invertible system for the first $n$ coefficients, up to bounded contributions from the others. The determinant is a Vandermonde determinant times non-zero falling factorials and a power of $x$. Subdivision and divided differences as above give~\eqref{eq:sublevel}, again with boundedly many components.

\subsection{Two coordinates}

We begin with the first row of Proposition~\ref{prop:rectangular}. Outside the fixed cube we have $1\ll T\ll R^{1.70}$. Since $\Theta>4$, we may use~\eqref{eq:sublevel} with $n=2$ and $i=3$. The levels with $|f_{\bd y}'''|\leq T/R^{13/60}$ contribute $O(1/R^{13/60})$ to $F$. For the others we sum~\eqref{eq:third derivative} over dyadic ranges $T/R^{13/60}\ll V\ll T$. As $(3-1.70)/6=13/60$ and $RV\gg R^{47/60}$, we obtain
    \[
    F(\bd y) \lesssim \frac{1}{R^{\frac{13}{60}}}.
    \]
Covering the box by rectangles of sides $R,1$ with bounded overlap, we may use~\eqref{eq:third moment} for three factors. At order eight this gives the exponent $3+5(13/60)>4.05$ outside the cube. Inside,~\eqref{eq:origin} and the volume of the box give $2+1.70+0.35=4.05$. Interpolating with the third moment for $k<8$, and using $F\ll1$ for $k>8$, proves the assertion.

\subsection{Three and four coordinates}

For the two remaining boxes we again estimate the eighth moment first, keeping $\Theta$ fixed. The pointwise bound we obtain for $F$ will suffice up to $|\bd y|=R^{5/7}$. Beyond this we use Theorem~\ref{thm:cone} to restrict the levels to short intervals. We give the argument for the two boxes together, starting from the third moment in one case and the fourth in the other.

Put $d\coloneqq m-1$ and let $A$ be the largest entry of $\bd a$. The side length $X=R^{a_0}$ of the cubes on which we use the square function estimate and a parameter $\rho$ for the second derivative are chosen as follows.
    \[
    \renewcommand{\arraystretch}{1.35}
    \begin{array}{c|c|c|c|c}
    m & \bd a & A & a_0 & \rho \\ \hline
    3 & (1.005,1,v) & 1.005 & \frac{v}{4} & 0.145 \\[1pt]
    4 & (1,1,1,0) & 1 & 0 & \frac{1}{5}
    \end{array}
    \]
We may assume $k>m$, since~\eqref{eq:third moment} and~\eqref{eq:fourth moment} give the required estimates for $k\leq m$ by H\"older's inequality. In particular $\Theta>4$.

\subsubsection*{The initial moment}

Outside a sufficiently large fixed cube, consider a dyadic range
    \[
    \Omega \coloneqq \{\bd y\in\CB:T\leq|\bd y|<2T\}, \qquad T = R^u, \qquad 0 \leq u \leq A.
    \]
For $u\leq5/7$ put $W\coloneqq\Omega$. For $u>5/7$ let $W$ be the union of the cubes of side $X$ in a fixed grid meeting $\Omega$. For any translate $W'$ of $W$ we claim that
    \begin{equation}
    \label{eq:local three}
    \langle\bd1_{W'}F^m\rangle \lesssim \frac{1}{R^g}, \qquad g \coloneqq m+A-u.
    \end{equation}
Indeed, for $m=3$ the projection onto the first two coordinates has side lengths $O(T)$ and $O(\min(T,R))$, and the third coordinate ranges over an interval of length $O(R^v)$. Thus $O(T)$ rectangles of sides $R,1$ suffice in the first two coordinates. By~\eqref{eq:third moment} we obtain
    \[
    \langle\bd1_{W'}F^3\rangle \lesssim \frac{TR\cdot R^v}{R^{A+1+v}}\frac{1}{R^3}.
    \]
For $m=4$ the fourth coordinate ranges over an interval of bounded length. In the first three variables we apply~\eqref{eq:fourth moment} on a bounded number of cubes of side $T$, giving
    \[
    \langle\bd1_{W'}F^4\rangle \lesssim \left(\frac{T}{R}\right)^3\frac{1}{(RT)^2} = R^{u-5}.
    \]
This proves~\eqref{eq:local three}.

\subsubsection*{The second derivative}

On $\Omega$ we may use~\eqref{eq:sublevel} with $n=3$ and $i=2$, since the fourth coefficient, if present, is bounded. We choose $V_0\coloneqq R^{(u-1)/2}$ so that the bound $(V_0/T)^{1/2}$ in~\eqref{eq:sublevel} equals the last term of~\eqref{eq:short arc} at $M=R$ and $V=V_0$. The contribution from $|f_{\bd y}''|\leq V_0$ is
    \[
    \ll \left(\frac{V_0}{T}\right)^{\frac{1}{2}}+\frac{1}{R} \ll \frac{1}{R^{\frac{1+u}{4}}}.
    \]
For $|f_{\bd y}''|\asymp V$ with $V_0\ll V\ll T$ we use~\eqref{eq:short arc} with $M=R$ and $l\ll(V/T)^{1/2}$. This gives
    \[
    \lesssim \left(\frac{V}{T}\right)^{\frac{1}{2}}\left(\frac{V}{R^2}\right)^{\frac{1}{3}}+\frac{1}{R}+\frac{1}{\sqrt{RV}}.
    \]
The first term is largest at the upper end and the last at the lower end. Summing dyadically, we obtain
    \begin{equation}
    \label{eq:whole}
    F \lesssim \frac{1}{R^h}, \qquad h \coloneqq \min\left(\frac{1+u}{4},\frac{2-u}{3}\right).
    \end{equation}
For $u\leq5/7$ the minimum is attained by the first entry. Together with~\eqref{eq:local three} this gives the exponent
    \[
    g+(8-m)h =
    \begin{cases}
    \displaystyle 5.255+\frac{u}{4} & \text{if} \ m=3, \\[4pt]
    6 & \text{if} \ m=4
    \end{cases}
    \]
for the eighth moment, which suffices.

Suppose henceforth that $u>5/7$. On each cube $Q$ in $W$, with centre $\bd y_0$, let $F_-$ and $F_+$ denote the contributions of the levels with
    \[
    |f_{\bd y_0}''(x)| < \frac{2T}{R^\rho} \quad \text{and} \quad |f_{\bd y_0}''(x)| \geq \frac{2T}{R^\rho},
    \]
respectively. The selection is fixed on $Q$. Since $X=o(T/R^\rho)$, the levels in $F_-$ satisfy $|f_{\bd y}''(x)|\ll T/R^\rho$ there. Stopping the preceding dyadic sum at this smaller upper limit gives on $Q\cap\Omega$
    \begin{equation}
    \label{eq:small second}
    F_- \lesssim \frac{1}{R^{h_-}}, \qquad h_- \coloneqq \min\left(\frac{1+u}{4},\frac{2-u}{3}+\frac{5\rho}{6}\right).
    \end{equation}

\subsubsection*{Localisation of the square function}

For the remaining levels the last term of~\eqref{eq:short arc} is small, and we can reduce the first term by restricting $x$ to a short interval. Put $q\coloneqq q_d$, so $q=4$ or $7$. We claim that
    \begin{equation}
    \label{eq:local}
    \langle\bd1_\Omega F_+^q\rangle \lesssim \frac{1}{R^q}+\frac{1}{R^{g+(q-m)\gamma}},
    \end{equation}
where
    \[
    \gamma \coloneqq \min\left(1,\frac{1+a_0}{d}+\frac{2-u}{3},\frac{1+u-\rho}{2}\right).
    \]

On each cube $Q$ use~\eqref{eq:kernel majorant} and split the non-zero harmonics into blocks as in Lemma~\ref{lem:smooth moment}. For one such block of size $M$ use a common Schwartz cutoff adapted to $Q$ with Fourier support in a ball of radius $c_2/X$ about zero. After a fixed linear change of coordinates, $V_m(x)$ is $x^{\Theta-1}\Phi_d(s)$ with $s$ an affine function of $1/x$ taking values in $[0,1]$. By a bounded subdivision in $x$ and division by a suitable signed multiple of $M$ on each piece we may take the radial variable in $[3/5,9/10]$. The Fourier uncertainty is now $O(c_2/(MX))$, so Theorem~\ref{thm:cone} applies with dyadic $U\asymp(MX)^{1/d}$.

Each sector restricts $x$ to an interval $I$ of length $O(1/(MX)^{1/d})$. Let $B_I$ denote the corresponding sum including the factor $1/R^2$ but without the cutoff. To allow for the tails of the cutoff, consider the translates
    \[
    Q+X\bd n, \qquad \bd n\in\ZZ^m, \qquad |\bd n| \leq R^{\frac{1}{10}}.
    \]
Keep the selection at the original centre $\bd y_0$. Since $a_0+1/10\leq0.35<u-\rho$, we have $T/R^\rho\ll|f_{\bd y}''(x)|\ll T$ for all selected levels on these translates. Thus~\eqref{eq:harmonic} and~\eqref{eq:short arc} give
    \begin{align*}
    |B_I| &\lesssim \frac{M}{R(MX)^{\frac{1}{d}}}\left(\frac{T}{R^2}\right)^{\frac{1}{3}}+\frac{1}{R}+\frac{\sqrt{MR^\rho}}{R\sqrt T} \\
    &\ll \frac{1}{R^\gamma}.
    \end{align*}
Indeed, each dyadic range of the second derivative consists of boundedly many intervals, also after imposing the selection at $\bd y_0$, and both terms involving $M$ are largest for $M=R$. Moreover $\sum_I|B_I|\ll F$ by~\eqref{eq:harmonic}. Since $q/2\leq m\leq q$, interpolation between the bounds $O(F^2)$ and $O_\varepsilon(R^{\varepsilon-\gamma}F)$ for the sum of squares gives
    \[
    \left(\sum_I|B_I|^2\right)^{\frac{q}{2}} \lesssim \frac{F^m}{R^{(q-m)\gamma}}.
    \]

Apply Theorem~\ref{thm:cone} with the cutoff and sum over $Q$. For each fixed $\bd n$ the translated cubes have disjoint interiors and union $W+X\bd n$, so~\eqref{eq:local three} applies. The weights from the cutoffs are $O_B(1/(1+|\bd n|)^B)$ for every $B>0$. Thus the sum over $\bd n$ converges, and the translates with $|\bd n|>R^{1/10}$ give an arbitrarily large power saving by the trivial bound for the sums. Summing the blocks costs only powers of $\log(2R)$. The zero harmonics give the first term of~\eqref{eq:local}, proving the claim.

\subsubsection*{Completion of the proof}

For $F_-^8$ use~\eqref{eq:local three} and~\eqref{eq:small second}. For $F_+^8$ use~\eqref{eq:local} and bound the remaining $8-q$ factors by~\eqref{eq:whole}. The respective exponents are
    \[
    g+(8-m)h_-, \qquad (8-q)h+\min(q,g+(q-m)\gamma).
    \]
We require $5.005+v/4$ for $m=3$ and $6$ for $m=4$. After subtracting the required exponent, both expressions are minima of affine functions of $u$ and, for $m=3$, of $v$. They are therefore concave, and it suffices to check the endpoints $u=5/7$ and $u=A$, taking $v=0,1$ when $m=3$. The smallest differences are
    \[
    \renewcommand{\arraystretch}{1.35}
    \begin{array}{c|cc}
    m & F_-^8 & F_+^8 \\ \hline
    3 & \frac{3}{400} & \frac{1}{600} \\[1pt]
    4 & 0 & \frac{1}{3}
    \end{array}
    \]
On the bounded cube~\eqref{eq:origin} gives $5.005+v$ and $6.5$, respectively, after normalising. This proves the required eighth moment estimates after summing over the dyadic ranges.

For three coordinates, interpolation with~\eqref{eq:third moment} and the bound $F\ll1$ give the second row of Proposition~\ref{prop:rectangular}. For four coordinates we interpolate with~\eqref{eq:fourth moment} at $X=R$ to obtain $2+k/2$ for $4\leq k\leq8$.

For $m=4$ and $k>8$ we claim that $F\lesssim1/R^{1/3}$ outside the fixed cube. This follows from~\eqref{eq:whole} for $1/3\leq u\leq1$. For $u<1/3$ we have
    \[
    F \lesssim \frac{T}{R}+\frac{1}{(RT)^{\frac{1}{3}}}.
    \]
Indeed, where $|f_{\bd y}'|\geq1$ there are $O(T)$ integer targets, each giving intervals of total length $O(\delta)$ at width $\delta$. On each remaining interval only boundedly many integers occur, and we argue as for~\eqref{eq:origin}, using the first three derivatives since $y_4$ is bounded. Thus the exponent outside the cube is $6+(k-8)/3$. Inside,~\eqref{eq:origin} gives $3+\min(4,2+(k-2)/4)$. Taking the smaller exponent gives the third row and completes the proof of Proposition~\ref{prop:rectangular}.

\appendix
\section{Two limitations of the argument}
\label{sec:limitations}

There are two different restrictions on the range of $\theta$ in the proof. The first concerns taking absolute values in~\eqref{eq:absolute sum}. The second concerns the information on the powers used in Proposition~\ref{prop:auxiliary}.

\subsection{Ordinary stationary points}

For the phase~\eqref{eq:phase} and $\Theta>2$ the left side of~\eqref{eq:absolute sum} is
    \begin{equation}
    \label{eq:absolute lower}
    \gg R^{k-1-\frac{\Theta-1}{2}}.
    \end{equation}
Indeed, restrict the $\ell_i/R$ to fixed disjoint subintervals of $(c,C)$, take $AR\leq h_2\leq2AR$ for a sufficiently large fixed $A$, and take $|h_i|\leq R$ for $i>2$. The value of $h_1$ required for $\phi'(t)=0$ is
    \[
    -\sum_{i=2}^kh_i\left(\frac{\ell_i+t}{\ell_1+t}\right)^{\Theta-1}.
    \]
Its derivative has constant sign and modulus $\asymp A$ because of the separation of the first two intervals. It therefore takes an integer value on $[1/4,3/4]$. All frequencies are $O_A(R)$ and hence allowed for sufficiently large $R$. For each of these $\gg R^{2k-1}$ tuples we have $|\phi''|\ll_A R^{\Theta-1}$. On an interval of length a sufficiently small constant times $1/R^{(\Theta-1)/2}$ about the stationary point, the phase varies by at most $1/10$. This proves~\eqref{eq:absolute lower}.

Thus even at $\Theta=2k-1$ the absolute estimate fails. It is for this reason that Lemma~\ref{lem:stationary} retains the signs in the sum over the frequencies.

\subsection{A comparison with integral powers}

Let $D$ be the least integer with $q_D\geq k$. In the original phase the power $\Theta$ determines both the size of $N$ and the function of the normalised level. To separate these roles consider the model
    \begin{equation}
    \label{eq:model}
    \phi_*(t) \coloneqq R^\Theta\sum_{j=1}^k h_j\left(\frac{\ell_j+t}{R}\right)^{D+1}, \qquad R\leq\ell_j\leq2R.
    \end{equation}
For $m\leq D+1$ the first $m$ derivatives give the powers $D,\ldots,D+1-m$. Adjoining $D+1-m$ low powers gives precisely the full system of monomials of degrees zero through $D$. The determinant condition in Lemma~\ref{lem:smooth moment} therefore holds for the enlarged system, as in the proof of Proposition~\ref{prop:auxiliary}.

\begin{proposition}
\label{prop:model}
Let $1\leq n\leq D$, $\Theta>n$ and $J_n\coloneqq n(D+1)-n(n-1)/2<k$. For~\eqref{eq:absolute sum} to hold with the phase~\eqref{eq:model} it is necessary that
    \[
    \Theta > (n+1)(k+1-J_n)-1.
    \]
\end{proposition}

\begin{proof}
The first $n$ derivatives vanish at zero if
    \[
    \sum_{j=1}^k h_j\ell_j^a = 0 \qquad (D+1-n\leq a\leq D).
    \]
We show that there are $\gg R^{2k-J_n}$ such tuples with distinct levels and $0<|h_j|\leq R$. Put $L\coloneqq\lfloor R\rfloor$ and
    \[
    G(\bd y) \coloneqq \sum_{R\leq\ell\leq2R}K_L\left(\sum_{a=D+1-n}^D y_a\ell^a\right), \qquad M \coloneqq \int_{[0,1]^n}G(\bd y)^k\,d\bd y.
    \]
On the box $\|y_a\|\leq c_1/R^{a+1}$ with sufficiently small $c_1>0$, we have $G\gg R^2$. Its measure is $\asymp1/R^{J_n}$, so $M\gg R^{2k-J_n}$. By orthogonality $M$ counts the solutions with weights in $[0,1]$. A given coincident pair contributes at most $L\int G^{k-1}$ by $K_L^2\leq LK_L$, and a given zero frequency contributes $O(R)\int G^{k-1}$. Both are $O(RM^{1-1/k})=o(M)$ by H\"older's inequality and $J_n<k$. This proves the claim.

Since $\phi_*^{(n+1)}\ll R^{\Theta-n}$, the phase varies by at most $1/10$ on an interval starting at zero of length a sufficiently small multiple of $R^{1-(\Theta+1)/(n+1)}$. Hence the left side of~\eqref{eq:absolute sum} for this model is
    \[
    \gg R^{k-J_n+1-\frac{\Theta+1}{n+1}},
    \]
which proves the proposition.
\end{proof}

Taking $n$ nearest to $D/3$ gives $k-J_n=2D^2/9+O(D)$. Since $D=\sqrt{2k}+O(1)$, the necessary lower bound for $\Theta$ has leading term $(4\sqrt2/27)k^{3/2}$, the same as in Section~\ref{sec:range}.

One can also retain the invertibility of the full system of $k$ derivatives used in the preliminary estimate for small $b$. For large $k$ replace $(x+u)^{D+1}$ in~\eqref{eq:model}, with $x=\ell_j/R$ and $u=t/R$, by
    \[
    (x+u)^{D+1}+\sum_{a=D+2}^k u^a x^{a-1}.
    \]
The proof of Proposition~\ref{prop:model} is unchanged. At $u=0$ the first $k$ derivatives in $u$ are non-zero multiples of the monomials of degrees $D,\ldots,0,D+1,\ldots,k-1$. The change of basis is uniformly invertible for $0\leq u\leq1/R$ by continuity. The determinants for the systems enlarged by low powers also remain bounded away from zero on $1\leq x\leq2$ by compactness.

This example limits what can be deduced from these non-vanishing determinants and size bounds alone. For the original sequence the exponent of the normalised level is $\Theta$ itself, which is much larger than $D+1$ in the range of interest. Exploiting this additional arithmetic information is one possible way to improve the range.

\section{A criterion involving the first derivative}
\label{sec:criterion}

We give a sufficient condition for Poissonian $k$-point correlations which makes use of the full precision available for the first derivative. Put $Y\coloneqq R^{k-1}$ and
    \begin{align*}
    M_\Theta(y,t) &\coloneqq \sum_{cR\leq\ell\leq CR}\frac{1}{\left(1+R\left\|y\left(\frac{\ell+t}{R}\right)^{\Theta-1}\right\|\right)^2}, \\
    \CW_{k,\Theta}(R) &\coloneqq \int_0^1\frac{1}{2Y}\int_{-Y}^Y M_\Theta(y,t)^k\,dy\,dt.
    \end{align*}
Thus $M_\Theta$ counts, with a weight, the levels at which a dilate of a shifted power is within $1/R$ of an integer. Since $M_\Theta(y,t)\gg R$ for $|y|\leq c_1/R$ with $c_1$ sufficiently small, we have $\CW_{k,\Theta}(R)\gg1$.

\begin{proposition}
\label{prop:criterion}
Let $\alpha>0$ and $k\geq3$ be an integer. Suppose that for some $\Delta\geq0$, the estimate
    \begin{equation}
    \label{eq:criterion mean}
    \CW_{k,\Theta}(R) \ll_\varepsilon R^{\Delta+\varepsilon}
    \end{equation}
holds for every fixed $0<c<C$ and every $\varepsilon>0$. Then the sequence $(\alpha n^\theta)$ has Poissonian $k$-point correlations whenever
    \[
    0 < \theta <
    \begin{cases}
    \displaystyle\frac{1}{2k-1} & \text{if} \ \Delta=0, \\[7pt]
    \displaystyle\min\left\{\frac{1}{3k},\frac{1}{2D+2(D+1)\Delta}\right\} & \text{if} \ \Delta>0,
    \end{cases}
    \]
where $D$ is the least positive integer such that $q_D\geq k$.
\end{proposition}

\begin{proof}
Fix an order $2\leq j\leq k$. Let $P_j(t)$ count the ordered $j$-tuples of pairs $(\ell_i,h_i)$ in the usual ranges, with repetitions and zero frequencies allowed, satisfying
    \[
    \left|\sum_{i=1}^j h_i\left(\frac{\ell_i+t}{R}\right)^{\Theta-1}\right| \leq \frac{1}{2Y}.
    \]
Then
    \begin{equation}
    \label{eq:spacing}
    \int_0^1P_j(t)\,dt \ll H^j\CW_{k,\Theta}(R)^{\frac{j}{k}}.
    \end{equation}
Indeed, argue as in~\eqref{eq:moment reduction} with the weight $(1-|y|/Y)_+/Y$, whose Fourier transform is bounded below by a positive constant on the target interval. Use $K_{2H+2}(u)\ll H/(1+R\|u\|)^2$ and apply H\"older's inequality in $y,t$.

We prove~\eqref{eq:absolute sum} at order $j$. For $b>j-2+0.01$ use the estimate for large $b$ in Section~\ref{sec:oscillation} with $\rho=0.01$. Also $b$ may be assumed bounded below by a sufficiently small positive constant depending on $k,\Theta$, since the Vandermonde estimate gives $|h_i|\ll R^{2j-1+jb-\Theta}=o(1)$ for smaller $b$. For the remaining ranges choose $0<\mu<b$. Throughout $|t-t_0|\leq1/R^{b-\mu}$ the terms of degrees $v=0,\ldots,k-1$ in the Taylor expansion of $\CS_1$ are
    \begin{equation}
    \label{eq:criterion taylor}
    \ll \min\left(R^{1+b-\Theta+v\mu},R^{1+\tau-v(1+b-\mu)}\right).
    \end{equation}
Here we use~\eqref{eq:small derivatives} through order $k$ even for $j<k$. The remainder has the second bound with $v=k$.

In the first case choose $\mu$ sufficiently small and fixed with $2\mu<b$. Since $b\leq k-2+0.01$, the first exponent is less than $1-k$ with a fixed margin, as is the exponent for the remainder. Thus the whole interval intersected with $[0,1]$ satisfies the condition defining $P_j(t)$. Each tuple is counted over a set of measure at least $1/R^{b-\mu}$. By~\eqref{eq:spacing} and~\eqref{eq:criterion mean}, the contribution of the dyadic range to~\eqref{eq:absolute sum} is
    \begin{equation}
    \label{eq:criterion trade}
    \ll R^{-\mu+\frac{\Delta j}{k}+\varepsilon+O_k(\tau)},
    \end{equation}
which suffices.

In the second case take a sufficiently small fixed $\rho>0$. If $b>2\Delta+\rho$, put $\mu=b/2$. For $v(1+b/2)\leq k+\rho$ the first exponent in~\eqref{eq:criterion taylor} is at most $1+b-\Theta+k+\rho<1-k$ with a fixed margin. For larger $v$ the second exponent suffices, and the remainder is admissible since $b>\rho$. Thus~\eqref{eq:criterion trade} applies and $\mu-\Delta j/k>\rho/2$.

Finally, if $b\leq2\Delta+\rho$, then $\Theta>(D+1)(1+b)+D-1$ with a fixed margin. Take $a\coloneqq b-\eta$ with $0<\eta<b$ sufficiently small and fixed. For $i\leq D+1$ and $0\leq v<D$ the exponent in~\eqref{eq:taylor} is at most
    \[
    (D+1)(1+b)-\Theta+(D-1)\eta < 1-D.
    \]
The remainder starting at degree $D$ is $O(R^{1-D+\tau})$. Lemma~\ref{lem:smooth moment} with $d=D$ applies to all $D+1$ sums at order $j\leq q_D$, giving $g=j$ in~\eqref{eq:gain} at this order. This completes the proof by Lemma~\ref{lem:weights}.
\end{proof}

Thus,~\eqref{eq:criterion mean} with $\Delta=0$ would reach the limit of~\eqref{eq:absolute sum} for all $k$. Even a bound with $\Delta\leq k^{3/4}$ for the relevant powers would give a denominator of order $k^{5/4}$. The averaging here is over the shift and dilation and leaves $\alpha$ fixed. Even for integral $\Theta$, the counting problem in~\eqref{eq:spacing} involves inequalities of width $R^{\Theta-k}$ after clearing the normalisation, together with a real shift. The estimates of Lutsko, Rome and Technau~\cite[Theorem~5]{LRT26+}, although uniform in the integer coefficients, concern exact diagonal equations.

\subsection*{A pointwise version}

One way to obtain a non-trivial value of $\Delta$ in~\eqref{eq:criterion mean} would be to establish the pointwise bound
    \begin{equation}
    \label{eq:pointwise question}
    M_\Theta(y,t) \ll_\varepsilon R^\varepsilon|y|^{\frac{1}{\Theta-1}} \qquad (1\leq|y|\leq Y,\ 0\leq t\leq1).
    \end{equation}
Indeed, for $0<|y|\leq1$ there are only boundedly many integer targets, and successive values of $y((\ell+t)/R)^{\Theta-1}$ are separated by $\gg|y|/R$. Summing the weights for each target gives $M_\Theta(y,t)\ll\min(R,1/|y|)$. Thus this range contributes $O(1)$ to $\CW_{k,\Theta}(R)$, since $Y=R^{k-1}$. On the remaining range~\eqref{eq:pointwise question} would give $\Delta=k(k-1)/(\Theta-1)$. The second part of Proposition~\ref{prop:criterion} would then apply for
    \[
    \Theta > 3k, \qquad (\Theta-2D)(\Theta-1) > 2(D+1)k(k-1).
    \]

The power of $|y|$ in this question has a simple arithmetic explanation. Take $\beta=\Theta-1$ to be an integer with $\beta\geq k$, put $R=Q^\beta$ for an integer $Q\geq2$, and take $y=R^a$ with $1\leq a\leq k-1$ an integer. When $t=0$ every multiple of $Q^{\beta-a}$ in $[R,2R]$ contributes one, so for $c=1$ and $C=2$,
    \[
    M_\Theta(y,0) \gg Q^a = y^{\frac{1}{\beta}}.
    \]
On the other hand, even for $y=R$ Theorem~\ref{thm:integer points} at order two gives only $O(R^{2/3})$ for the number of levels within $1/R$ of an integer. We leave~\eqref{eq:pointwise question} open. The averaged condition~\eqref{eq:criterion mean} allows for exceptional dilations and shifts of the kind illustrated by this example.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}